\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[hmargin=30mm,top=31mm,bottom=30mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,allbordercolors={0 0 0},bookmarksdepth=2,
 pdftitle={Quantitative genericity for entropic neural ODEs and residual networks}}
\allowdisplaybreaks[1]\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{assumption}[theorem]{Assumption}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\e}{\varepsilon}
\newcommand{\HH}{\mathcal H}

\newcommand{\BB}{\mathcal B}

\newcommand{\GG}{\Gamma}
\newcommand{\II}{\mathcal I}
\newcommand{\KL}{\mathrm{KL}}

\newcommand{\tr}{\mathsf T}
\newcommand{\av}{\mathsf A}
\newcommand{\mesh}{\mathfrak h}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}

\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\wh}{\widehat}
\newcommand{\wt}{\widetilde}

\newcommand{\diver}{\operatorname{div}}

\newcommand{\argmin}{\operatorname{argmin}}

\title[Quantitative genericity for entropic neural ODEs]
  {Quantitative genericity for entropic\\
   neural ODEs and residual networks}
\author{Zijun Meng}
\date{January 2, 2027}

\begin{document}
\begin{abstract}
We study the smallest second variation $\lambda_N$ at a global minimizer of an entropy-regularized neural ODE trained on $N$ observations. For fixed uniformly bounded labels and independent features with a common compactly supported $C^2$ density, the minimizer is almost surely unique and $\E[\lambda_N^{-1}]\le C\sqrt N$ in relative-density coordinates. The estimate holds uniformly on sufficiently fine Euler grids with probability-valued layers. It is sharp for a fixed tanh field with squared loss, a single target and a rotation-invariant feature law. When the mean data laws converge and the grid is fixed or the mesh vanishes, the bound improves to $o(\sqrt N)$ if the singular population minimizers have zero one-dimensional Hausdorff measure in weighted total variation. The proof detects small curvature by finitely many input perturbations and localizes an integration by parts to the corresponding adjoint projections. We also compare the optimal local Polyak--{\L}ojasiewicz coefficient with the Hessian gap and give first-order depth estimates for controls and gaps at a unique stable continuum optimum.
\end{abstract}
\maketitle
\begingroup
\linespread{1.25}\selectfont
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}
A network transports $N$ input features with a common distribution of parameters at each layer. The terminal loss is averaged over the examples and a relative entropy penalty is paid once. How likely is the optimal control to have very small curvature when the input features are sampled at random? This matters for the local rate of optimization and for the sensitivity of the control to depth discretization.

Denote by $\lambda_N$ the infimum of the second variation over centered perturbations $r_t m_t$ of an optimum $m$ with $\int r_t^2\dd m_t\dd t=1$. We set $\lambda_N=0$ in case of nonuniqueness. Under the assumptions of Section~\ref{sec:model}, for fixed bounded labels and independent inputs drawn from a common compactly supported $C^2$ density we prove
\begin{equation}\label{eq:intro}
 \E[\lambda_N^{-1}]\le C\sqrt N,\qquad
 \Prob(\lambda_N\le s)\le C s\sqrt N \quad(s>0).
\end{equation}
No curvature assumption is imposed on a population optimum. With the entropy weight, horizon, dimensions, model and sampling density fixed, the bounds also hold for each sufficiently fine deterministic Euler partition, uniformly in the number and relative sizes of the layers.

The exponent of $N$ in the first bound is sharp even for the field $a_0\tanh(a_1\cdot x+a_2)$ and squared loss. Our example has one fixed target and an anisotropic parameter prior. The population law is invariant under rotations about the target axis, yet every optimal trajectory from the origin moves a definite distance off that axis. Rotating the control therefore gives a genuine null direction at a population optimum. In an empirical problem the same direction has curvature controlled by a sample fluctuation. We bound this fluctuation uniformly over the selected controls.

Daudin and Delarue \cite{DD} establish generic stability for entropic neural ODEs. Under a discrimination hypothesis they show that the restriction of an optimal control to every strictly later starting time is the unique stable optimum from the state reached then. They deduce openness and density in the joint time--law space, and a local Polyak--{\L}ojasiewicz (PL) inequality uniform on compact subsets of the good set. Their conclusion along optimal paths is stronger than a statement about almost every initial input. We perturb features at a prescribed horizon, with no discrimination assumption in the upper bound. This gives a probability estimate for a fixed sample size and also treats discrete depth.

The key step is to detect small curvature in an infinite-dimensional control space by differentiating in the data. A unit variation of small energy must change the initial adjoint by a definite amount. To see this we use the linearized Gibbs equation to propagate the state and adjoint variations \emph{forward} from their initial values. As functions of a single feature--label pair, the initial adjoint variations lie in a bounded Lipschitz class. A finite family of smooth fields detects them all, independently of sample size and depth. At a point of second-order expansion of the value $V$, comparison with simultaneous input and control variations bounds inverse curvature by a sum of directional second derivatives of $-V$ plus a constant. An integration by parts along each field costs at most the standard deviation of a sum of centered scores.

What must be true of the population problem for the square-root rate to occur? Suppose the mean empirical laws converge and the grid is fixed or the mesh vanishes. An integration by parts localized in the scalar value derivative along each test field bounds the leading term by the lengths of the corresponding projections of the singular population minimizers. In particular, even countably many singular minimizers give $o(\sqrt N)$. If all population minimizers are stable, the expectation stays bounded even when several minimizers compete. Section~\ref{sec:pop} controls the contribution of rare samples needed for this last assertion.

We give three applications. First, a finite family of small random input deformations gives a reciprocal-gap estimate for arbitrary compactly supported laws, including atomic ones. Second, the best local PL coefficient is comparable to the Hessian gap, with a lower bound valid on a ball in square-root relative entropy of radius proportional to the gap. This allows perturbations with unbounded density ratios. Third, for a fixed law with a unique stable continuous optimum, all sufficiently fine Euler discretizations have a unique stable optimum. The controls and gaps converge at first order in the mesh. Corollary~\ref{cor:near} also estimates trajectories of approximately optimal discrete controls, addressing the question in \cite[p.~13]{DD} for probability-valued layers.

\subsection{Related work}\label{sec:related}
\subsubsection*{Control and genericity}
Jabir, \v Si\v ska and Szpruch \cite{JSS} develop relaxed optimal control and mean-field Langevin dynamics for neural ODEs. The closest results for the present functional are \cite[Theorems 2.8, 2.23, 4.1 and 5.1]{DD}. Our Hessian uses their quadratic form in score coordinates. Section~\ref{sec:boundaries} shows why fixed-horizon genericity alone does not imply their optimal-continuation theorem. Initial-value sensitivity, uniqueness and absence of conjugate points have classical precedents \cite[Theorem 4.2]{FC} and \cite[Theorem 4.5]{CFS}. Bressan, Mazzola and Nguyen \cite[Theorem 4.1]{BMN} obtain geometric estimates on exceptional initial conditions for generic terminal costs in finite-dimensional control. Here the terminal loss is fixed. Mean-field semiconcavity and sensitivity are developed in \cite{BF}. See \cite{CS,CJMS} for regularity along optimal trajectories and approximation in regions of strong regularity in diffusive mean-field control.

\subsubsection*{Sampling in optimal control}
Scagliotti \cite{Scag} approximates an ensemble of controlled systems by finite subensembles via $\Gamma$-convergence. Melnikov and Milz \cite{MM} give nonasymptotic sampling rates for optimal values and critical points of ODE control problems with uncertain inputs. We ask how small the curvature at the empirical optimum can be, even when the population problem has a continuum of minimizers.

\subsubsection*{Random objectives}
Separation by derivatives in random data is an established route to almost sure uniqueness \cite{Cox}. Generic nondegeneracy in shallow analytic networks under random targets is studied in \cite{BD}. The empirical landscape results of \cite{MBM,LTW} compare derivatives with those of a population objective under quantitative geometric assumptions. A degenerate saddle with a negative direction and a flat set of population minima present different issues. We allow the latter. Hansen and Sokol \cite[Theorems 2--3]{HS} show how the singular part of a distributional second derivative affects integration by parts in nonconvex least squares. We use the corresponding one-sided bound for a semiconcave value and control its contraction with a finite family of vector fields independent of $N$. For a connection between an inverse Hessian and prediction stability under a regularity assumption on the selected estimator, see \cite[Theorem 3]{Kharel}. For a related use of a cutoff and its bounded primitive in a density estimate, see \cite[proof of Theorem~3.1]{NV}. We apply this device to the directional derivative of the value to localize inverse curvature near projections of singular minimizers.

\subsubsection*{Symmetry and sample fluctuations}
Fluctuations over a population solution set occur in stochastic programming \cite[Theorem~3.2]{Shapiro}. A finite-dimensional analogue of our scaling follows from the projection geometry in \cite[Example~3]{HS}. For iid standard Gaussian vectors $Z_i$ in $\R^d$, minimize $(2N)^{-1}\sum_i |u-Z_i|^2$ over the unit sphere. At $u=\bar Z/|\bar Z|$ the Hessian in each unit tangent direction equals $|\bar Z|$, whose expected reciprocal is proportional to $\sqrt N$ for $d\ge2$. In a Gaussian Hopfield model, Bovier, van Enter and Niederhauser \cite[Theorem~3 and Proposition~3.4]{BvEN} study random selection of a direction under rotational symmetry in law. Weakly broken symmetries and small curvature also appear in representation learning \cite{BM} and neural network Hessians \cite{KR}. In Section~\ref{sec:sharp} the population input law has a rotational symmetry that a sample typically loses. We prove a uniform lower bound on the norm of the corresponding control variation and estimate its curvature at the selected global optimum.

\subsubsection*{Functional inequalities}
Local nonlinear log-Sobolev inequalities near stationary laws are studied in \cite{MR,Mon}. Choi, Jeong and Seo \cite{CJS} obtain a Wasserstein {\L}ojasiewicz inequality in a nonconvex McKean--Vlasov model. Wang and Chizat \cite[Theorems 3.1--3.2]{WC} use coercivity in density coordinates to prove local convergence in $\chi^2$ for mean-field dynamics. Explicit gap dependence for entropy and Gibbs residuals in special models also appears in \cite[Lemma 20 and Remark 11]{SW}. For neural ODEs see \cite{Isobe,BPV}. Our comparison concerns the PL inequality itself in integrated KL neighborhoods, including a converse upper estimate for the best local coefficient. Its constants are uniform over the empirical data box and the grids, which permits using \eqref{eq:intro}.

\subsubsection*{Discretization}
The passage from coercivity to error bounds for discretized control problems has a long history, including \cite{DH,DHV}. Thorpe and van Gennip \cite{TvG} prove variational convergence of a residual network model. Finite-network PL near random initialization occurs in \cite{MWSB}. The depth and width limits of training for a bounded number of steps are studied in \cite{Chizat,CCM}. Our Euler approximation retains the entire control distribution at every layer. The randomness is in the observations. Neither the sample size nor the number of layers is a particle approximation of the parameter measure.

\section{Model and principal results}\label{sec:model}
Fix $T,\e>0$ and dimensions $d,l,p\ge1$. Features, labels and parameters lie respectively in $\R^d,\R^l,\R^p$. The data law $\gamma$ is supported on a compact box $K\subset\R^{d+l}$. Write $\av$ for expectation over $(x,y)\sim\gamma$, reserving $\E$ for external randomness such as sampling. In an empirical problem $\av f=N^{-1}\sum_{i=1}^N f(x_i,y_i)$. All assertions uniform on a box allow enlarging it by one fixed neighborhood. The letter $C$ denotes finite upper bounds and $c$ positive lower bounds which may change between appearances. Unless specified, they may depend on $T,\e,K$, the dimensions and $b,L,\ell$.

\begin{assumption}\label{ass:model}
The terminal loss $L\colon\R^{d+l}\to\R$ is $C^3$ and bounded below. The field $b\colon\R^d\times\R^p\to\R^d$ is $C^4$ with
\[
 \abs{D_x^i D_a^j b(x,a)}
 \le B_0(1+|a|^{i+1})(1+|x|^j),\qquad 0\le i+j\le4.
\]
The prior $\pi(\dd a)=Z^{-1}e^{-\ell(a)}\dd a$ has $\ell\in C^2$ and
$D^2\ell(a)\succeq b_0(1+|a|^2)I$ for some $b_0>0$.
\end{assumption}
This includes $b(x,a)=a_0\sigma(a_1\cdot x+a_2)$ with $a_0,a_1\in\R^d$, $a_2\in\R$ and $\sigma$ bounded with bounded continuous derivatives through order four. Squared loss is allowed. For comparison, discrimination in \cite{DD} requires that $\E[b(X,a)\cdot Z]=0$ for every $a$ imply $\E[Z\mid X]=0$ for arbitrary random $X$ and integrable $Z$. We require neither this property nor $b(x,0)=0$. The assumption excludes the usual Gaussian prior and nonsmooth ReLU.

\subsection{Time conventions and cost}
Write $\tau=0$ for continuous time, and $\tau=(0=t_0<t_1<\cdots<t_M=T)$ for a partition with $h_k=t_{k+1}-t_k$ and $\mesh=\max_k h_k$. Put $\mesh=0$ in continuous time. Denote the layer measure by $\alpha$, Lebesgue measure in continuous time and mass $h_k$ at each $k=0,\ldots,M-1$ in discrete time. An integral without explicit layer limits covers the whole layer space. We use $t$ as its generic index. The control is a measurable probability kernel $\nu_t$, identified up to $\alpha$-null sets. Define
\[
 D(\nu\mid\mu)=\int\KL(\nu_t\mid\mu_t)\dd\alpha(t),
 \qquad \KL(P\mid Q)=\int\log(\mathrm dP/\mathrm dQ)\dd P
\]
when $P\ll Q$, and $+\infty$ otherwise. Admissibility means $D(\nu\mid\pi)<\infty$, using the constant kernel $\pi$. With $b(z,\nu)=\int b(z,a)\dd\nu(a)$, the state starts at $X_0=x$ and solves
\begin{equation}\label{eq:state}
 \dot X_t=b(X_t,\nu_t)
 \quad\text{or}\quad
 X_{k+1}=X_k+h_k b(X_k,\nu_k).
\end{equation}
We write $X_T$ for the final state in either case. Set
\begin{equation}\label{eq:cost}
 F_\tau(\nu)=\av L(X_T,y),\quad
 J_\tau(\nu)=F_\tau(\nu)+\e D(\nu\mid\pi),\quad
 V_\tau(\gamma)=\inf_\nu J_\tau(\nu).
\end{equation}
We suppress subscripts when possible. For an optimum $m$, set
\[
 \HH_m=\left\{r\in L^2(m_t\dd\alpha(t))\ \bigg|\ 
           \int r_t\dd m_t=0\text{ for a.e. }t\right\}.
\]
For bounded $r\in\HH_m$ write
\begin{equation}\label{eq:Q}
 Q_m(r)=\left.\frac{\mathrm d^2}{\mathrm ds^2}J((1+sr)m)\right|_{s=0},
 \qquad \lambda(m)=\inf_{\|r\|_{\HH_m}=1}Q_m(r).
\end{equation}
The infimum uses the continuous extension proved below. We call a minimizer \emph{stable} if $\lambda(m)>0$. This gap concerns the distribution of parameters at each layer. A network trained with finitely many particles would have a different Hessian. Define $\lambda_\tau(\gamma)$ to be the gap at the unique minimizer, and zero if there is more than one. We use $1/0=+\infty$.

\subsection{Statements}
\begin{theorem}[Empirical conditioning]\label{th:main}
Under Assumption~\ref{ass:model}, there is $h_*>0$ depending only on the model and $K$ with the following properties. Fix $N\ge1$, labels in the label box and any time convention with $\mesh\le h_*$. For Lebesgue-almost every vector of features in the feature box the minimizer is unique and stable. In continuous time the assertion holds on $\R^{dN}$ for each fixed label vector.

Let the $x_i$ be independent, with densities $f_i\in C_c^2(\R^d)$ supported in the box. Set $I_i=\int_{\{f_i>0\}}|\nabla f_i|^2/f_i$. Then
\begin{equation}\label{eq:main}
 \E\frac1{\lambda_\tau(\gamma_N)}
 \le C\left(1+\sqrt{N+\sum_{i=1}^N I_i}\right),
 \qquad \gamma_N=N^{-1}\sum_i\delta_{(x_i,y_i)} .
\end{equation}
Here $C$ is independent of the densities, labels, $N$ and grid within these restrictions. In particular \eqref{eq:intro} holds for a common density with a constant allowed to depend on that density.
\end{theorem}
The exceptional set may depend on the partition. One may take a countable collection simultaneously for the almost sure assertion. The moment bound applies separately to each grid. The result extends by conditioning to random labels if the features are conditionally independent given the labels, meet the same density and support assumptions almost surely and have uniformly bounded conditional Fisher information.

\begin{theorem}[Sharpness with squared loss]\label{th:sharp}
There is a fixed model satisfying Assumption~\ref{ass:model} with $d=l=3$,
\[
 b(x,a)=a_0\tanh(a_1\cdot x+a_2),\qquad L(x,y)=|x-y|^2,
\]
a single fixed label for every observation and iid features with a fixed radial $C_c^\infty$ density, for which
\begin{equation}\label{eq:sharpmom}
 \E\exp\!\left(cN\lambda_\tau(\gamma_N)^2\right)\le 3,\qquad
 c\sqrt N\le \E[\lambda_\tau(\gamma_N)^{-1}]\le C\sqrt N .
\end{equation}
In particular, for each $0<\delta<1$,
\begin{equation}\label{eq:sharpconf}
 \Prob\!\left\{\frac{c\delta}{\sqrt N}\le\lambda_\tau(\gamma_N)
       \le C\sqrt{\frac{\log(6/\delta)}{N}}\right\}\ge 1-\delta .
\end{equation}
These estimates hold for every $N\ge1$, in continuous time and for each sufficiently fine deterministic grid, with uniform constants.
\end{theorem}
The proof in Section~\ref{sec:sharp} uses an anisotropic prior that is invariant under rotations fixing the target. Appendix~\ref{sec:scalar} gives a complementary example with an exact formula for the gap, valid even on coarse grids.

\begin{theorem}[Depth approximation]\label{th:depth}
For any fixed law in $K$, $|V_\tau-V_0|\le C\mesh$. Suppose its continuous optimum $m$ is unique and has positive gap $\lambda$. For every sufficiently fine partition, the discrete optimum $m^\tau$ is unique and stable. Extend it as a constant kernel on each cell. With $\kappa=\min(1,\lambda)$,
\begin{equation}\label{eq:depth}
 \sqrt{D(m^\tau\mid m)}+\sqrt{D(m\mid m^\tau)}
 +|\lambda_\tau(\gamma)-\lambda|
 \le C\mesh/\kappa .
\end{equation}
Both entropies here use ordinary time. The threshold for sufficiently fine discretization may depend on the law, whereas $C$ depends only on the box and model.
\end{theorem}
Theorem~\ref{th:deform} treats perturbations of full laws, Theorem~\ref{th:pl} gives the quantitative PL comparison and Theorem~\ref{th:pop} gives a necessary condition for square-root growth. None of the estimates requires existence of a training flow.

\section{Control calculus uniform in depth}\label{sec:calc}
Set $w_j(a)=1+|a|^j$. Use the space $\BB=L^1(w_4\dd\pi\dd\alpha)$ for signed control densities, freely identifying densities with their kernels. Write
\[
 |\sigma_t|_4=\int w_4\dd|\sigma_t|,\qquad
 \|\sigma\|_\BB=\int |\sigma_t|_4\dd\alpha(t).
\]
On bounded subsets of $\BB$ the state equation extends to signed controls. We use this extension only to differentiate the terminal term.

\begin{lemma}[Trajectories and variations]\label{lem:var}
On $\|\mu\|_\BB\le R$, the state, its derivatives with respect to control and initial feature through total order three, and the corresponding derivatives of the frozen loss $L(X_T,y)$ including label derivatives are uniformly bounded on $K$ for directions of norm at most one. The bounds may depend on $R$. The adjoint
\begin{equation}\label{eq:adj}
 P_T=\nabla_x L(X_T,y),\qquad
 \dot P_t=-A_t^\tr P_t\quad\text{or}\quad P_k=(I+h_k A_k)^\tr P_{k+1},
 \qquad A_t=D_x b(X_t,\mu_t),
\end{equation}
has the analogous bounds through order two. Write $P_t^+=P_t$ in continuous time and $P_k^+=P_{k+1}$ on a grid. Then
\begin{equation}\label{eq:g}
 DF(\mu)[\sigma]=\int g_{\mu,t}(a)\dd\sigma_t(a)\dd\alpha(t),
 \qquad g_{\mu,t}(a)=\av[P_t^+\cdot b(X_t,a)].
\end{equation}
The gradient of the frozen loss in the initial feature is $P_0$. For $0\le i,j\le 2$, the control derivatives satisfy
\begin{equation}\label{eq:gder}
 |D_\mu^iD_a^j g_{\mu,t}(a)[\sigma_1,\ldots,\sigma_i]|
 \le C_R w_{i+1}(a)\prod_{u=1}^i\|\sigma_u\|_\BB .
\end{equation}
\end{lemma}
\begin{proof}
By the field bounds, the sup norms of $D_x^i b(\cdot,\mu_t)$ for $0\le i\le3$ are at most $C|\mu_t|_4$. In particular the displacement is bounded by $CR$. The continuous equation has a unique absolutely continuous solution by the integrable Lipschitz bound. In both time conventions the solution operator for the inhomogeneous linearized state equation is bounded from initial vector and layer $L^1$ forcing to the sup norm by $e^{CR}$, using $\prod_k(1+Ch_k|\mu_k|_4)\le e^{CR}$. The same estimate holds backwards for the transposed equation.

Here are details for differentiating on this space. Replace $x$ and $\mu$ by $x+\sum s_i v_i$ and $\mu+\sum s_i\sigma_i$ with at most three scalar parameters. For a nonempty set $S$ of derivative indices let $U_S$ denote the mixed state derivative. Its equation has linear part $A U_S$ and forcing
\begin{align*}
 &\sum_{\mathcal D\in\mathcal P(S),\,|\mathcal D|\ge2}
 D_x^{|\mathcal D|} b(X,\mu)[U_D:D\in\mathcal D]\\
 &\hspace{8mm}+\sum_{i\in S}\ \sum_{\mathcal D\in\mathcal P(S\setminus\{i\})}
 D_x^{|\mathcal D|} b(X,\sigma_i)[U_D:D\in\mathcal D],
\end{align*}
where $\mathcal P(S)$ denotes set partitions and the empty partition in the second sum contributes $b(X,\sigma_i)$. On a grid the equation is the forward difference quotient with coefficients at $k$. Initial values are $v_i$ for singletons and zero otherwise. Induction gives the stated bounds since the forcing is dominated by a constant times $|\mu_t|_4+\sum_i|\sigma_{i,t}|_4$ for unit directions. For continuous time the same induction justifies differentiation. Subtract the integral equations, use the mean value formula for each coefficient, and apply dominated convergence to the forcing differences followed by the linear estimate. The dominator is integrable for the fixed directions. Multilinearity and these bounds suffice for all segment Taylor formulas below. The chain rule on the bounded reachable set proves the loss estimates. Applying the same argument to \eqref{eq:adj} requires at most three spatial derivatives of the field and of the loss.

Pair the first variation with $P$. Integration by parts in time, or summation of $P_{k+1}\cdot U_{k+1}-P_k\cdot U_k$, gives the initial gradient and \eqref{eq:g}. Finally differentiate $P^+\cdot b(X,a)$, using the state bounds and the growth of $D_x^iD_a^j b$ on the reachable set. This gives \eqref{eq:gder}.
\end{proof}

\subsection{Minimizers and the Gibbs map}
Define the Gibbs response by
\begin{equation}\label{eq:gibbs}
 \GG[\mu]_t(\dd a)=
 \frac{\exp(-g_{\mu,t}(a)/\e)}{\int\exp(-g_{\mu,t}/\e)\dd\pi}\,\pi(\dd a).
\end{equation}
Two estimates on Gibbs kernels will be useful. If $|g_i|\le Cw_1$ and $|g_1-g_0|\le \eta w_2$ pointwise with $\eta\ge0$, let $p_i$ be the corresponding normalized densities with respect to $\pi$. Then
\begin{align}
 &\int e^{c|a|^4}p_i\dd\pi\le C',\qquad
 |\log(p_1/p_0)|\le C'\eta w_2, \label{eq:tails}\\
 &\int w_j|p_1-p_0|\dd\pi+
 \left(\int w_j^2|\sqrt{p_1}-\sqrt{p_0}|^2\dd\pi\right)^{1/2}
 \le C_j\eta,\qquad
 \KL(p_1\pi\mid p_0\pi)\le C'\eta^2 .\label{eq:interp}
\end{align}
Here and below $j$ may be any fixed nonnegative integer when only polynomial moments are involved. Indeed $\ell\ge c_1|a|^4-C_1$ by integration of its lower Hessian bound. The interpolating potentials $g_s=(1-s)g_0+sg_1$ have uniformly bounded normalizers bounded away from zero. Differentiating their log densities gives $-\e^{-1}(g_1-g_0-\int(g_1-g_0)p_s\dd\pi)$. Integrate this identity and the induced derivatives of $p_s,\sqrt{p_s}$ to obtain the bounds. The sum of the two directed entropies equals $\int(p_1-p_0)\log(p_1/p_0)\dd\pi$, proving the last estimate.

\begin{lemma}[Existence and stationarity]\label{lem:exist}
A minimizer exists for every $\gamma$ and $\tau$ under consideration. All minimizers satisfy $m=\GG[m]$ and admit versions with the uniform moment bound \eqref{eq:tails} at every layer. This bound holds for $\GG[\mu]$ whenever $\|\mu\|_\BB\le R$, with constants depending on $R$.
\end{lemma}
\begin{proof}
The entropy variational bound, applied to a small multiple of $|a|^4$, gives $\|\nu\|_\BB\le C(1+D(\nu\mid\pi))$. Compare with the cost of $\pi$ and use the lower bound on $L$. Minimizing sequences can be taken in a fixed ball of $\BB$ with bounded entropy. The joint measures $\nu_t\dd\alpha(t)$ are tight with fixed marginal and bounded fourth moments. A weak limit disintegrates with the same marginal, and integrated entropy is lower semicontinuous by the variational formula for the relative entropy of the joint measures of equal mass.

For continuous time the flows are equicontinuous in $x$ by the linear estimate and in time by
$\int_I\int w_1\dd\nu_t\dd t\le C|I|^{3/4}$. A subsequence converges uniformly on the compact input box and time interval. To identify the limit in the integral equation, replace the state in the integrand by its limit at a cost bounded by $C\int|\nu_t|_4\dd t$ times the sup error. Then truncate $a$, using the fourth moment, and use weak convergence. The interval endpoints have zero time mass. This identifies the limiting flow uniquely. On a fixed grid weak convergence holds cell by cell and induction gives the same conclusion. Thus the terminal cost converges. This proves existence, and the argument also allows initial laws varying weakly in $K$.

For any admissible $v$, compare $m$ with $(1-s)m+sv$ for $0<s<1$. Convexity of the entropy and \eqref{eq:g} give
\[
 0\le DF(m)[v-m]+\e D(v\mid\pi)-\e D(m\mid\pi)
 =\e\left(D(v\mid\GG[m])-D(m\mid\GG[m])\right).
\]
The linear growth of $g_m$ makes the response admissible by \eqref{eq:tails}. Taking $v=\GG[m]$ proves the assertion. The same growth estimate holds on bounded control balls.
\end{proof}

\begin{lemma}[Dependence on the law]\label{lem:compact}
For fixed $\tau$ the graph of the minimizer correspondence over probability laws on $K$ is compact in weak law and strong $\BB$ topology. The set of laws with a unique optimum is Borel and the optimum is continuous on this set.
\end{lemma}
\begin{proof}
Take a sequence of laws converging weakly. The preceding compactness argument gives a weak limit point of optimal joint measures. Comparing with every fixed competitor proves optimality at the limit. For the adjoints in continuous time, \eqref{eq:adj} and the layerwise moments give equicontinuity in time. The spatial bounds in Lemma~\ref{lem:var} give equicontinuity in $(x,y)$. Pass to their integral equations exactly as for the states, now truncating a quadratic-growth integrand. For fixed discrete depth the backward recursion suffices. Consequently $g$ converges uniformly in $t$ on each compact parameter set, by uniform convergence of the trajectories and weak convergence of the laws against an equicontinuous bounded family. Formula \eqref{eq:gibbs} and uniform tails give strong $\BB$ convergence. This proves compactness. The laws admitting a pair of minimizers at distance at least $1/j$ form a compact projection for each $j\ge1$. Taking their union proves the Borel assertion. Uniqueness identifies every subsequential limit.
\end{proof}

\subsection{The Hessian and its realization on a common space}
For $m$ optimal write $\Pi_m$ for subtraction of the $m_t$-mean at each layer and $\sigma=rm$. We have
\begin{equation}\label{eq:Bembed}
 \|rm\|_\BB\le C\|r\|_{\HH_m},\qquad
 |r_t m_t|_4\le C\|r_t\|_{L^2(m_t)}
\end{equation}
by Cauchy--Schwarz and the layerwise moments. Denote the first variations of $X,P$ by $U,W$. With $B_t=D_x^2 b(X_t,m_t)[U_t]+D_x b(X_t,\sigma_t)$, where the bracket contracts one spatial index, they satisfy
\begin{align}
 \dot U&=A U+b(X,\sigma),& \dot W&=-A^\tr W-B^\tr P,\label{eq:lin}\\
 U_{k+1}&=(I+h_k A_k)U_k+h_k b(X_k,\sigma_k),&
 W_k&=(I+h_k A_k)^\tr W_{k+1}+h_k B_k^\tr P_{k+1}.\label{eq:lind}
\end{align}
These are the two time conventions, both with $U_0=0$ and $W_T=L_{xx}(X_T,y)U_T$. Write $Dg_m[\sigma]$ for the control derivative. In either case
\begin{equation}\label{eq:Dg}
 (Dg_m[\sigma])_t(a)=
 \av\left[W_t^+\cdot b(X_t,a)+P_t^+\cdot D_xb(X_t,a)U_t\right].
\end{equation}

\begin{proposition}[Hessian]\label{prop:H}
The quadratic form in \eqref{eq:Q} is represented on $\HH_m$ by a bounded self-adjoint operator
\begin{equation}\label{eq:H}
 H_m r=\e r+\Pi_m Dg_m[rm],\qquad 0\preceq H_m\preceq C I .
\end{equation}
The second summand is compact. Thus $\lambda(m)\le\e$, and $\lambda(m)>0$ exactly when the null space is trivial. On the uniqueness set at fixed $\tau$ the gap is Borel measurable.
\end{proposition}
\begin{proof}
For bounded centered scores, differentiation of $(1+sr)\log(1+sr)$ gives the entropy contribution $\e\|r\|^2$. The remaining form is $D^2F(m)[rm,rm]$. Equations \eqref{eq:gder} and \eqref{eq:Bembed} give boundedness and \eqref{eq:H}, and the symmetric second derivative gives self-adjointness. Minimality gives nonnegativity. Truncation followed by centering is dense in $\HH_m$.

For unit scores the variations are bounded uniformly in the data and equicontinuous there by Lemma~\ref{lem:var}. In continuous time \eqref{eq:lin} and \eqref{eq:Bembed} give a common time modulus $C(|I|+\sqrt{|I|})$ on intervals $I$. On a fixed grid there are finitely many layers. Arzel\`a--Ascoli and \eqref{eq:Dg} now give relative compactness in $L^2(m_t\dd\alpha)$, since $w_2$ is square integrable there. The spectral conclusions follow from the compact self-adjoint spectral theorem and infinite dimensionality of $\HH_m$. In particular, the bound by $\e$ also follows by testing an orthonormal sequence.

To see measurability, take a countable set of bounded continuous test functions on the layer--parameter space with compact support whose rational span is dense in $L^2$ for every finite Borel measure there. Such a set exists by separability of $C_0$ and regularity. Use the entire countable rational span as tests. Center them separately under each $m_t$. Along convergence in Lemma~\ref{lem:compact}, the centered densities times $m$ converge in $\BB$ by the uniform layer moments and the integrated variation bound, and the squared norms converge. The linear equations show convergence of the numerators as well, using the varying law against continuous functions on $K$. Taking the infimum of the countable Rayleigh quotients with positive denominators proves measurability.
\end{proof}

Write $\mathcal L=L^2(\dd\pi\dd\alpha)$, $p_t=\mathrm dm_t/\mathrm d\pi$ and
\begin{equation}\label{eq:S}
 S_m v=\left[\sqrt{p_t}\,v_t-p_t\int v_t\sqrt{p_t}\dd\pi\right]\pi .
\end{equation}
This maps $\mathcal L$ to centered kernels. Its $\BB$ norm on the unit ball is bounded by \eqref{eq:Bembed}. Orthogonal projection onto the complement of $\sqrt{p_t}$ layer by layer followed by the score isometry gives
\begin{equation}\label{eq:common}
 \lambda(m)=\inf_{\|v\|_{\mathcal L}=1}
 \left\{\e+D^2F(m)[S_m v,S_m v]\right\}.
\end{equation}
Indeed the added normal directions have curvature $\e$, which cannot lower the infimum. For a discrete grid identify $\mathcal L$ with the step subspace of $L^2(\dd\pi\dd t)$ and use cell averaging on the latter before applying $S_m$. The infimum over the whole space stays the same for the same reason.

\section{Detecting a nearly null direction}\label{sec:observ}
For any vector field $Z$ on the data define $\|Z\|_\gamma^2=\av|Z|^2$. For a control $m$ and direction $r$ set
\[
 p_m(z,y)=P_0(z,y),\qquad w_{m,r}(z,y)=W_0(z,y).
\]
These expressions refer to the solutions for a free initial point $z$ with label $y$, keeping the control and direction fixed. To avoid confusion with the density in \eqref{eq:S}, $p_m$ always carries a control subscript. In particular $\|w_{m,r}\|_\gamma$ measures the mixed derivative of the terminal loss along the actual data.

\begin{lemma}[Forward estimates]\label{lem:forward}
There are constants $C$ and $h_*>0$ depending only on $K$ and the model such that whenever $\mesh\le h_*$,
\begin{align}
 \|m^1-m^2\|_\BB &\le C\|p_{m^1}-p_{m^2}\|_\gamma ,
                       \label{eq:nonlin}\\
 \|r\|_{\HH_m} &\le C(\|H_m r\|_{\HH_m}+\|w_{m,r}\|_\gamma).\label{eq:observ}
\end{align}
Here $m^1,m^2$ are any two optima for the same data and $r\in\HH_m$ at any optimum $m$. On a fixed enlarged box we also have
\begin{align}
 \|p_{m^1}-p_{m^2}\|_{C^1}&\le C\|m^1-m^2\|_\BB,\qquad
 \|w_{m,r}\|_{C^1}\le C\|r\|_{\HH_m}.\label{eq:smoothw}
\end{align}
\end{lemma}
\begin{proof}
For two optima let $u_t=\|\Delta X_t\|_\gamma$, $v_t=\|\Delta P_t\|_\gamma$ and $a_t=|m_t^1-m_t^2|_4$. Use $v_t^+=v_t$ or $v_k^+=v_{k+1}$. The difference of the potentials \eqref{eq:g} is bounded by $Cw_2(a)(u_t+v_t^+)$, by Cauchy--Schwarz and the bounded adjoints. The Gibbs identity and \eqref{eq:interp} imply $a_t\le C(u_t+v_t^+)$. The state and adjoint equations give, on a grid,
\begin{equation}\label{eq:recursive}
 u_{k+1}\le u_k+Ch_k(u_k+a_k),\qquad
 v_{k+1}\le v_k+Ch_k(v_{k+1}+u_k+a_k).
\end{equation}
For the second estimate, subtract the backward recursions, put the next adjoint difference alone on one side, and use the bound $C(u_k+a_k)$ for the coefficient difference in data norm. All bounds use the layerwise moments from Lemma~\ref{lem:exist}. In continuous time the integral bounds read
\[
 u_t\le C\int_0^t(u_s+a_s)\dd s,\qquad
 v_t\le v_0+C\int_0^t(v_s+u_s+a_s)\dd s .
\]

For the linearized problem set $u_t=\|U_t\|_\gamma$, $v_t=\|W_t\|_\gamma$, $a_t=\|r_t\|_{L^2(m_t)}$ and $s_t=\|(H_m r)_t\|_{L^2(m_t)}$. Equations \eqref{eq:lin}--\eqref{eq:lind} and \eqref{eq:Bembed} give the same state and costate bounds. By \eqref{eq:Dg}--\eqref{eq:H}, centering being a contraction in $L^2$,
\begin{equation}\label{eq:forcing}
 a_t\le C(u_t+v_t^++s_t).
\end{equation}
Thus both systems obey the same estimates, with $s=0$ in the first.

In continuous time Gronwall gives $\sup(u+v)\le C(v_0+\int s\dd\alpha)$. On a grid substitute \eqref{eq:forcing} in the second inequality of \eqref{eq:recursive}. For $Ch_k\le 1/2$ with the resulting constant,
\[
 v_{k+1}\le(1+C'h_k)v_k+C'h_k(u_k+s_k).
\]
Insert this in the first inequality. Iteration of the resulting bound for $u_{k+1}+v_{k+1}$ gives the same supremum estimate since $\sum h_k=T$. Integrate \eqref{eq:forcing} in $L^1(\alpha)$ for the nonlinear case and in $L^2(\alpha)$ for the linearized case. This proves \eqref{eq:nonlin} and \eqref{eq:observ}. Finally \eqref{eq:smoothw} follows from the mixed control and data derivatives in Lemma~\ref{lem:var}, by interpolation between the two controls for the first estimate and by \eqref{eq:Bembed} for the second.
\end{proof}

\begin{corollary}[A finite set of data directions]\label{cor:net}
There exist $q_*,b_*>0$ and finitely many smooth vector fields $\psi_1,\ldots,\psi_J$ on a neighborhood of $K$, independent of $\gamma$ and the grid with $\mesh\le h_*$, such that, for every unit score with $Q_m(r)\le q_*$,
\[
 \max_j\av[\psi_j(x,y)\cdot w_{m,r}(x,y)]\ge b_* .
\]
\end{corollary}
\begin{proof}
Positivity and boundedness give $\|H_m r\|^2\le\|H_m\|Q_m(r)$. Choose $q_*$ sufficiently small in \eqref{eq:observ} to obtain $\|w_{m,r}\|_\gamma\ge b>0$. All these fields lie in a fixed $C^1$ ball on the enlarged box by \eqref{eq:smoothw}. Arzel\`a--Ascoli and smooth approximation give a finite uniform net with error $b/2$. For a matching element, writing $w=w_{m,r}$,
$\av[\psi_j\cdot w]\ge\|w\|_\gamma^2-(b/2)\|w\|_\gamma\ge b^2/2$.
This proves the claim. We may always append a zero field to make the list nonempty. The size of the net may be large in the feature and label dimensions. Compare the use of finitely many tests on a compact set of measures in \cite[Lemma 7]{BC}. Here \eqref{eq:observ} supplies the uniform separation needed before choosing the tests.
\end{proof}

\section{Second-order contact and sampling}\label{sec:sample}
We give a common contact argument for the empirical and full-law problems. Take a probability space with initial data $(x,y)$ and deform the initial feature to
\[
 z_\theta=x+\sum_{j=1}^q\theta_j G_j,\qquad \theta\in\Omega\subset\R^q ,
\]
where the $G_j$ are fixed bounded random vectors. The labels are unchanged. Work on open convex parameter sets where the deformed data stay in the chosen box. Write $J(\theta,\nu)$ for the cost and $V(\theta)$ for its minimum. Use $\av$ for expectation on the original probability space. In the empirical problem $\theta$ may simply be the list of all initial coordinates, with $x=0$ in the display.

\begin{lemma}[Contact inequality]\label{lem:contact}
The value $V$ is locally Lipschitz and semiconcave. At every differentiability point and for every minimizing control $m$,
\begin{equation}\label{eq:contact1}
 DV(\theta)\xi=\av[p_m(z_\theta,y)\cdot G],\qquad G=\sum_j \xi_jG_j.
\end{equation}
At a point of second-order Taylor expansion with symmetric matrix $D^2_A V(\theta)$,
\begin{equation}\label{eq:contact2}
 |\av[w_{m,r}(z_\theta,y)\cdot G]|^2
 \le Q_m(r)\left(D_{\theta\theta}^2J(\theta,m)[\xi,\xi]-D_A^2V(\theta)[\xi,\xi]\right)
\end{equation}
for all $r\in\HH_m$. The parenthesis is nonnegative and $|D_{\theta\theta}^2J(\theta,m)[\xi,\xi]|\le C\av |G|^2$.
\end{lemma}
\begin{proof}
Minimization can be restricted to a common entropy sublevel by comparison with the prior. Each fixed-control cost there has first derivative bounded in direction $\xi$ by $C\av|G|$ and second derivative bounded by $C\av|G|^2$, by Lemma~\ref{lem:var}. Subtracting a common quadratic makes these functions concave. Their infimum is concave, and the common Lipschitz bound passes to the infimum. At a differentiability point the fixed optimal cost touches $V$ from above, giving \eqref{eq:contact1}. At a second-order point compare
\[
 V(\theta+s\xi)\le J(\theta+s\xi,(1+s t r)m)
\]
for any real $t$ and bounded centered $r$, with $s$ small enough for positivity. The constant and linear terms agree, since the first score derivative vanishes at the minimum. After multiplication by $2/s^2$ the limiting inequality is
\[
 0\le D_{\theta\theta}^2J[\xi,\xi]-D_A^2V[\xi,\xi]
      +2t\av[w_{m,r}\cdot G]+t^2 Q_m(r).
\]
The mixed term follows by differentiating the fixed-control input gradient. The discriminant bound, including the case $Q_m(r)=0$, gives \eqref{eq:contact2}. Approximation and \eqref{eq:smoothw} extend it to all scores.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Let $\theta=(x_1,\ldots,x_N)$. At differentiability points $p_m(x_i,y_i)=N\nabla_i V$ for every optimizer by \eqref{eq:contact1}. Thus \eqref{eq:nonlin} gives uniqueness. At a point of second-order Taylor expansion set
\[
 G^j(\theta)=(\psi_j(x_i,y_i))_{i=1}^N,\qquad
 B_j=C_j-D_A^2V[G^j,G^j],
\]
where $C_j=C\|\psi_j\|_\infty^2$ upper bounds the corresponding frozen quadratic form. The direction $G^j(\theta)$ is held fixed in applying Lemma~\ref{lem:contact}. Each $B_j$ is nonnegative. A unit score with $Q_m(r)\le q_*$ satisfies $b_*^2\le Q_m(r)\sum_j B_j$ by Corollary~\ref{cor:net}. For other scores the reciprocal is at most $q_*^{-1}$. Consequently
\begin{equation}\label{eq:key}
 \lambda_\tau(\gamma_N)>0,\qquad
 \lambda_\tau(\gamma_N)^{-1}
 \le q_*^{-1}+b_*^{-2}\sum_{j=1}^J B_j .
\end{equation}
This uses no eigenvector selection. Alexandrov's theorem for semiconcave functions \cite{Cannarsa} gives the required second-order expansion almost everywhere. In continuous time exhaustion by boxes gives the unrestricted assertion.

We prove the one-sided integration by parts needed to average \eqref{eq:key}. Fix one field $\psi$ and write $G=(\psi(x_i,y_i))_i$, $f=\prod_i f_i$. Mollify $V$ on a neighborhood of the product support by a smooth compactly supported mollifier at scale $\eta$, writing $V_\eta$ for the result. The frozen bounds imply
\[
 |\nabla_i V_\eta|\le C/N,\qquad D^2 V_\eta\preceq (C/N) I.
\]
The second inequality follows by concavity after subtracting $(C/2N)\sum_i|x_i|^2$. At every Alexandrov point, $D^2V_\eta\to D_A^2V$ by integrating the second-order Taylor expansion against the differentiated mollifier. The $o(\eta^2)$ remainder contributes $o(1)$ since its multiplier has $L^1$ norm $O(\eta^{-2})$ for fixed $N$. Thus $-D^2 V_\eta[G,G]$ has a uniform lower bound. By Fatou and a single integration by parts,
\begin{align}
 \E[-D_A^2V[G,G]]
 &\le\liminf_{\eta\downarrow0}\E[-D^2 V_\eta[G,G]]\notag\\
 &=\liminf_{\eta\downarrow0}\E\left[
 (DV_\eta\cdot G)\sum_i S_i+DV_\eta\cdot (DG)G\right],\label{eq:ibp}\\
 S_i&=\diver_x\psi(x_i,y_i)+\psi(x_i,y_i)\cdot\nabla\log f_i(x_i).\notag
\end{align}
Indeed the divergence of $fG$ is $f\sum S_i$ almost everywhere, and the derivative of the other factor $G$ produces $(DG)G$. At zeros of a nonnegative differentiable density its gradient vanishes. One may define its log score as zero there. Both $DV_\eta\cdot G$ and $DV_\eta\cdot (DG)G$ are bounded independently of $N$ because $DG$ is block diagonal.

Each $S_i$ has zero mean by integration of a compactly supported divergence. Its second moment is at most $C(1+I_i)$. Finiteness follows from $|\nabla f_i|^2\le2\|D^2 f_i\|_\infty f_i$, obtained by minimizing the quadratic Taylor upper bound along the negative gradient, and compact support. Independence and Cauchy--Schwarz now bound the right side of \eqref{eq:ibp} by $C(1+\sqrt{N+\sum_i I_i})$. Summing over the fixed net proves \eqref{eq:main}. Markov's inequality gives \eqref{eq:intro}.
\end{proof}

\begin{remark}
The inequality in \eqref{eq:ibp} matters. Replacing it by equality would ignore possible jumps between optimizers. The mollification argument keeps the useful sign without assumptions about the geometry of the switching set. Also, finite first inverse moment implies $\Prob(\lambda\le s)=o(s)$ for each fixed problem as $s\downarrow0$ by dominated convergence applied to $\lambda^{-1}\mathbf1_{\{\lambda\le s\}}$. Our sharpness assertion concerns the dependence on $N$.
\end{remark}

\subsection{Random deformations of a full data law}
\begin{theorem}\label{th:deform}
For the fixed box there exist smooth fields $\phi_1,\ldots,\phi_J$ and $\rho_0>0$ independent of the data law, with the following property in continuous time and on each fixed grid of sufficiently small mesh. For $0<\rho\le\rho_0$ and $\theta$ uniform on $[-\rho,\rho]^J$, the law
\[
 \gamma_\theta=\operatorname{Law}\left(x+\sum_j\theta_j\phi_j(x,y),y\right),
 \qquad (x,y)\sim\gamma,
\]
has a unique stable optimum almost surely and
$\E_\theta[\lambda_\tau(\gamma_\theta)^{-1}]\le C(1+\rho^{-1})$.
Here the law is formed for fixed $\theta$. The fields may use the labels.
\end{theorem}
\begin{proof}
Enlarge the box to contain a unit neighborhood. Use the constants and mesh threshold for this enlarged box throughout. Consider all the unit-score fields from Corollary~\ref{cor:net} on this enlarged box and all fields
\[
 \frac{p_{m^1}-p_{m^2}}{\|p_{m^1}-p_{m^2}\|_{\gamma'}}
\]
for two different optima at any law $\gamma'$ there. The denominator is positive by \eqref{eq:nonlin}. The fields have uniformly bounded $C^1$ norms by \eqref{eq:nonlin} and \eqref{eq:smoothw}. Take a smooth uniform net of accuracy $\min(1,b)/4$, with $b$ the lower norm bound in the corollary. Use this net as the list of $\phi_j$, appending a zero field if necessary. Choose $\rho_0$ so small that on a neighborhood of the parameter cube all displacements stay within the enlargement and evaluating any of the above fields at the displaced point changes its value by at most $\min(1,b)/4$.

At differentiability points of the deformed value the difference of initial adjoints at two optima pairs to zero against each $\phi_j(x,y)$ by \eqref{eq:contact1}. If different, its normalized field at the displaced points has data norm one and is within $1/2$ of one of these fields at the original points. Their pairing is at least $1/2$, a contradiction. The same approximation for $w$ and coordinate directions in \eqref{eq:contact2} retains the lower bound $b^2/2$ for the pairing, since the total approximation error is at most $b/2$. Thus \eqref{eq:key} holds with $B_j=C\|\phi_j\|_\infty^2-D_A^2V[e_j,e_j]$. Integrate over the cube by mollifying as in \eqref{eq:ibp}. Each first coordinate derivative of the mollifications is bounded by $C$. Along each line in that coordinate, the integral of minus the second derivative is at most $2C$ by the fundamental theorem of calculus. Fatou's inequality and division by $2\rho$ give the claim.
\end{proof}

\begin{remark}[Additive smoothing]\label{rem:smoothing}
One can add reference mass to the sample before optimizing. Fix a probability law $\eta$ on $K$ and a deterministic weight $0\le a<1$. Set
\[
 \bar\gamma_N=(1-a)\gamma_N+a\eta .
\]
For atomless $\eta$ and at least two distinct sample atoms, Meng \cite[Section~2]{Meng} characterizes the closed segment of Laplace smoothings by agreement on events. The added mass here is $a/(1-a)$. For \emph{any} fixed $\eta$, the almost-everywhere uniqueness and stability in Theorem~\ref{th:main} on $K$ and the bound \eqref{eq:main} extend to $\bar\gamma_N$ for $a\le a_0$, where $a_0>0$ depends only on $K$ and the model. The constants are uniform, but exceptional sets may depend on $a$ and $\eta$.

Indeed, realize the two components on a disjoint union so that even coincident atoms can be varied separately. At a differentiability point of the resulting value, \eqref{eq:contact1} gives $\nabla_i V=(1-a)p_m(x_i,y_i)/N$. Thus the adjoint difference $p$ of any two optima vanishes on the sample. By Lemma~\ref{lem:forward},
\[
 \|p\|_{\bar\gamma_N}\le\sqrt a\,\|p\|_\infty
 \le C\sqrt a\,\|p\|_{\bar\gamma_N}.
\]
For $C\sqrt{a_0}<1$, \eqref{eq:nonlin} gives uniqueness. For a unit score of energy at most $q_*$, take $j$ from Corollary~\ref{cor:net} for the mixed law. With $w=w_{m,r}$, \eqref{eq:smoothw} gives
\[
 (1-a)\int\psi_j\cdot w\,\dd\gamma_N
 \ge b_*-a\|\psi_j\|_\infty\|w\|_\infty\ge b_*/2
\]
after decreasing $a_0$. This is the pairing in \eqref{eq:contact2} for a perturbation of the sample alone. The first derivative bound per observation and the semiconcavity bound are both at most $C(1-a)/N$. Thus \eqref{eq:key} holds with $b_*/2$ in place of $b_*$, and the integration by parts \eqref{eq:ibp} uses the same product density as before.
\end{remark}

\section{Curvature, growth and local PL}\label{sec:pl}
For admissible $\nu$ use relative Fisher information with respect to the response at that same control. We set
\begin{equation}\label{eq:fisher}
 \II(\nu)=4\e^2\int\!\int
 \left|\nabla_a\sqrt{\frac{\mathrm d\nu_t}{\mathrm d\GG[\nu]_t}}\right|^2
 \dd\GG[\nu]_t\dd\alpha(t).
\end{equation}
We use weak derivatives in the weighted Sobolev space and the value $+\infty$ if this quantity is not defined or integrable. For smooth positive densities this is $\e^2$ times the integrated mean square under $\nu$ of $\nabla_a\log(\nu_t/\GG[\nu]_t)$. This formulation needs no upper growth restriction on $\nabla\ell$. We say that $c_{\rm loc}(m)$ is the supremum of $c\ge0$ for which some $\delta>0$ gives $\II(\nu)\ge c(J(\nu)-J(m))$ whenever $D(\nu\mid m)\le\delta^2$.

\begin{theorem}[Local comparison]\label{th:pl}
Let $m$ be a stable global minimizer, possibly one of several. Put $\lambda=\lambda(m)$ and $\kappa=\min(1,\lambda)$. There are constants $c,C>0$ uniform on $K$ and over all grids and continuous time such that, with $d=\sqrt{D(\nu\mid m)}$ and $e=\sqrt{D(\nu\mid\GG[\nu])}$,
\begin{align}
 d\le c\kappa\quad\Longrightarrow\quad
 &c\kappa d^2\le J(\nu)-J(m)\le C d^2,\label{eq:growth}\\
 &d\le Ce/\kappa,\qquad
 J(\nu)-J(m)\le (C/\kappa)e^2\le(C'/\kappa)\II(\nu).\label{eq:PL}
\end{align}
Moreover $c\lambda\le c_{\rm loc}(m)\le C\lambda$.
\end{theorem}
The letter $d$ in this section denotes a distance scale, distinct from the feature dimension. The upper estimate for $c_{\rm loc}$ is independent of how small a neighborhood is chosen. We make no optimality assertion about the radius. The use of square-root KL is significant since the ratio $\nu/m$ need not be in $L^2(m)$ even at arbitrarily small KL.

\subsection{Two entropy estimates}
If $\rho$ has a uniform exponential fourth moment as in \eqref{eq:tails}, then
\begin{equation}\label{eq:CKP}
 \|\nu-\rho\|_\BB\le C\left(\sqrt{D(\nu\mid\rho)}+D(\nu\mid\rho)\right).
\end{equation}
For completeness, at a fixed layer let $|\phi|\le w_4$. The exponential moment and Taylor's formula give $\log\int\exp(s(\phi-\int\phi\dd\rho))\dd\rho\le Cs^2$ for $0<s\le s_0$, uniformly in $\phi$. The entropy variational formula gives $\int\phi\dd(\nu-\rho)\le \KL(\nu\mid\rho)/s+Cs$. Choose $s$ to be the smaller of $s_0$ and the square root of the entropy, taking a limit at zero. Supremize over $\phi$, integrate in time and apply Cauchy--Schwarz. This is the weighted Pinsker estimate of the type in \cite{BV}.

Also, for $\|\nu\|_\BB\le R$,
\begin{equation}\label{eq:lsi}
 D(\nu\mid\GG[\nu])\le C_R\II(\nu).
\end{equation}
Here are details for the uniformity in the layer variable. Put $f=g_{\nu,t}/\e$. Equations \eqref{eq:gder} give $|f|+|\nabla f|+|D^2 f|\le C_R w_1$. Take a smooth cutoff $\chi_L$ equal to one on $|a|\le L$ and zero for $|a|\ge 2L$, with derivatives of order $j=1,2$ bounded by $C L^{-j}$. For sufficiently large $L$ depending only on $R$ and the model, $\ell+(1-\chi_L)f$ has Hessian at least $(b_0/2)I$. Indeed outside the inner ball the added Hessian has norm at most $C'_R(1+|a|)$, dominated by the quadratic lower bound. The removed potential $\chi_L f$ has uniformly bounded oscillation. The Bakry--\'Emery criterion and bounded perturbation principle \cite[Corollary 5.7.2 and Proposition 5.1.6]{BGL} give a common log-Sobolev constant. Apply the inequality to the square root in \eqref{eq:fisher} and integrate. Smooth compactly supported functions approximate weighted $H^1$ functions by cutoff and local mollification, as the density is positive and continuous. Lower semicontinuity of entropy gives the assertion in that space. This is the same cutoff mechanism as in \cite[Lemma 2.12]{DD}.

\subsection{A response in the tangent space}
Throughout the following proof take $d$ smaller than a uniform constant. Equation \eqref{eq:CKP} gives $\|\nu-m\|_\BB\le Cd$. Put $\xi=\GG[\nu]$, $q=\log(\xi/m)$ and $u=\xi/m-1$. The bounds \eqref{eq:gder} and \eqref{eq:tails} imply
\begin{equation}\label{eq:qest}
 |q_t(a)|\le Cd\,w_2(a),\qquad
 \|u\|_{\HH_m}\le Cd,\qquad
 \|u-\Pi_m q\|_{\HH_m}\le Cd^2.
\end{equation}
Indeed $u=e^q-1$ is centered and $|e^z-1-z|\le C|z|^2e^{|z|}$. All powers of $w_2$ times a fixed exponential of $w_2$ are uniformly integrable under $m_t$. Expanding $e^q q-e^q+1$ and $(e^q-1)^2$ to second order gives
\begin{equation}\label{eq:entexp}
 D(\xi\mid m)=\tfrac12\|u\|^2+O(d^3),\qquad D(m\mid\xi)=O(d^2),
\end{equation}
where the unmarked norm is in $\HH_m$. The cubic remainders are bounded in absolute value by $C|q|^3e^{2|q|}$. The reverse estimate also follows from \eqref{eq:interp}. In this section double integrals over kernels include $\dd\alpha$.

By splitting $\nu=m+(\nu-m)$ in $e^2=d^2-\int q\dd\nu$, we get $e\le Cd$. Applying \eqref{eq:CKP} at $\xi$ now gives $\|\nu-\xi\|_\BB\le Ce$. In the other direction the identity
\[
 d^2=e^2+D(\xi\mid m)+\int q\dd(\nu-\xi)
 \le e^2+\|u\|^2+Cde
\]
uses $\log v\le v-1$. It implies
\begin{equation}\label{eq:dec}
 d\le C(e+\|u\|).
\end{equation}
In particular none of these estimates requires a square-integrable score for $\nu$ itself.

\begin{proof}[Proof of Theorem~\ref{th:pl}, lower PL and growth bounds]
Since $\e\Pi_m q=-\Pi_m(g_\nu-g_m)$ and $um=\xi-m$, the Hessian formula yields
\[
 H_m u
 =\e(u-\Pi_m q)+\Pi_m(g_\xi-g_\nu)
   +\Pi_m\left(Dg_m[\xi-m]-(g_\xi-g_m)\right).
\]
The middle term before centering is bounded by $Ce w_2$ and the last by $Cd^2 w_3$, by \eqref{eq:gder} and \eqref{eq:qest}. Hence
\begin{equation}\label{eq:approxH}
 \|H_m u\|\le C(e+d^2),\qquad
 d\le (C/\kappa)(e+d^2)
\end{equation}
by \eqref{eq:dec} and coercivity. For $d\le c\kappa$ with sufficiently small $c$ we absorb the last term. Thus $d\le Ce/\kappa$, $d^2\le Ce$ and $d^3\le Ce^2/\kappa$.

For any admissible $\mu$ the Gibbs identity gives exactly
\begin{equation}\label{eq:cancel}
 J(\mu)-J(m)=\e D(\mu\mid m)+F(\mu)-F(m)-DF(m)[\mu-m].
\end{equation}
At $\mu=\nu$ this yields the upper growth estimate. At $\mu=\xi$, using \eqref{eq:entexp} and the third derivative bound,
\begin{align}
 J(\xi)-J(m)&=\tfrac12\la u,H_mu\ra+O(d^3), \label{eq:Gcost}\\
 J(\nu)-J(\xi)&=\e e^2+\int(g_\xi-g_\nu)\dd(\nu-\xi)+O(\|\nu-\xi\|_\BB^2)
 =O(e^2).\label{eq:rescost}
\end{align}
The second line expands $F$ at $\xi$ and uses the log density of $\xi$ relative to $\pi$. In the first line $\la u,H_mu\ra\le\|u\|\|H_mu\|\le Ce^2/\kappa$. This proves \eqref{eq:PL} with \eqref{eq:lsi}.

For the lower growth estimate we first show $e^2\le C(J(\nu)-J(m))$. Along $\nu_s=(1-s)\nu+s\xi$, convexity of relative entropy, Taylor expansion of $F$ at $\nu$, and \eqref{eq:gibbs} give
\[
 J(\nu_s)-J(\nu)\le -s\e e^2+Cs^2\|\xi-\nu\|_\BB^2 .
\]
Choose a fixed $s\in(0,1]$ small enough, since $\|\xi-\nu\|_\BB\le Ce$. Global optimality of $m$ proves the claim. By \eqref{eq:Gcost}--\eqref{eq:rescost},
\[
 \tfrac12\kappa\|u\|^2\le J(\nu)-J(m)+C(e^2+d^3).
\]
Together with \eqref{eq:dec} this gives $\kappa d^2\le C(J(\nu)-J(m))+Cd^3$. Decrease $c$ once more to absorb $Cd^3$. As $\kappa\ge\lambda/\max(1,\e)$, the lower bound on $c_{\rm loc}$ follows.
\end{proof}

\subsection{Upper bound for the best coefficient}
\begin{proof}[Completion of the proof of Theorem~\ref{th:pl}]
Suppose first that $0<\lambda<\e/2$. By Proposition~\ref{prop:H} a unit eigenvector $r$ for $\lambda$ exists, with representative
\[
 r=-(\e-\lambda)^{-1}\Pi_m Dg_m[rm].
\]
It satisfies $|r_t(a)|+|\nabla_a r_t(a)|\le Cw_2(a)$ by \eqref{eq:gder}. For any centered unit score with these bounds form the admissible tilt
\[
 m^s_t=\frac{\exp(s r_t)m_t}{\int\exp(s r_t)\dd m_t}.
\]
The tails imply $\|m^s-m-srm\|_\BB=O(s^2)$ and $D(m^s\mid m)=s^2/2+O(|s|^3)$ by Taylor expansion of the exponential and log normalizer. Consequently \eqref{eq:cancel} gives $J(m^s)-J(m)=s^2 Q_m(r)/2+O(|s|^3)$. Differentiating the log ratio in \eqref{eq:fisher} cancels both the prior and the layer constants, giving
\[
 \e\nabla_a\log(m^s/\GG[m^s])=
 s\e\nabla_a r+\nabla_a(g_{m^s}-g_m)
 =s\nabla_a(H_m r)+O(s^2w_3).
\]
The last remainder follows from \eqref{eq:gder}. Squaring and integrating, using the exponential tails to replace $m^s$ by $m$ in the limit, gives
\begin{equation}\label{eq:limratio}
 c_{\rm loc}(m)\le
 \lim_{s\to0}\frac{\II(m^s)}{J(m^s)-J(m)}
 =\frac{2\int|\nabla_a(H_mr)|^2\dd m_t\dd\alpha(t)}{Q_m(r)}.
\end{equation}
For the eigenvector this is at most $C\lambda$. If $\lambda\ge\e/2$, center $\sin(a_1)$ layerwise and normalize in $\HH_m$. The normalizing norm is bounded away from zero by \eqref{eq:gibbs} on a fixed ball where the sine varies, and $T>0$. This score and its parameter derivative are uniformly bounded. In \eqref{eq:limratio} the numerator is bounded and $Q_m(r)\ge\e/2$, giving $c_{\rm loc}(m)\le C\lambda$ after changing the constant.
\end{proof}

\begin{corollary}\label{cor:confidence}
With a common density as in Theorem~\ref{th:main}, for each fixed admissible fine grid or continuous time and $0<\delta<1$, with probability at least $1-\delta$,
\[
 \sqrt{D(\nu\mid m)}\le c\,\delta/\sqrt N
 \quad\Longrightarrow\quad
 \II(\nu)\ge (c\,\delta/\sqrt N)(J(\nu)-J(m)).
\]
The assertion holds for all test controls simultaneously on that event.
\end{corollary}
\begin{proof}
Use \eqref{eq:intro} at $s=c_1\delta/\sqrt N\le1$, with $c_1$ sufficiently small, and then Theorem~\ref{th:pl}.
\end{proof}

\begin{remark}
There is a conditional dynamical consequence. If a training curve has continuous $D(\nu^s\mid m)$, absolutely continuous energy with derivative $-\II(\nu^s)$, and starts at square-root KL at most $c_1\kappa^{3/2}$, it stays within the radius $c\kappa$ of Theorem~\ref{th:pl} for sufficiently small $c_1$. Indeed its initial gap is at most $Cc_1^2\kappa^3$, whereas a first exit costs at least $c'\kappa^3$ by \eqref{eq:growth}. The gap then decays at least exponentially with exponent $c''\kappa$ by \eqref{eq:PL}. Existence and the dissipation identity for such a curve are separate questions.
\end{remark}

\section{Consistency of Euler minimizers and gaps}\label{sec:depth}
Here $\tau$ is a grid and $I_k=[t_k,t_{k+1})$. All discrete kernels are identified with their step extensions. For a time-dependent signed kernel $\sigma$, write $\bar\sigma_k=h_k^{-1}\int_{I_k}\sigma_t\dd t$. We compare the two terminal functionals before comparing the optimal controls. The argument must allow variations oscillating within a single cell.

\begin{lemma}[Uniform consistency]\label{lem:Euler}
Let $\mu$ be a probability kernel with $\mu_t\ll\pi$ almost everywhere and $\sup_t|\mu_t|_4\le R$ up to null sets. Then, with grid quantities extended as step functions,
\begin{align}
 |F_\tau(\bar\mu)-F_0(\mu)|&\le C_R\mesh,\label{eq:E1}\\
 |g_{\tau,\bar\mu,t}(a)-g_{0,\mu,t}(a)|&\le C_R\mesh\,w_2(a).\label{eq:E2}
\end{align}
For any signed density kernel with $\int_0^T|\sigma_t|_4^2\dd t\le1$,
\begin{equation}\label{eq:E3}
 \left|D^2F_\tau(\bar\mu)[\bar\sigma,\bar\sigma]
       -D^2F_0(\mu)[\sigma,\sigma]\right|\le C_R\mesh .
\end{equation}
\end{lemma}
\begin{proof}
Use hats for grid quantities. The continuous $X,P$ are Lipschitz in time with a common bound. Replacing $X_t$ in the state integral over $I_k$ by $X_{t_k}$ costs at most $Ch_k^2$ and integrates the remaining coefficient exactly. Thus the maximal nodal error is $O(\mesh)$ by forward iteration. In the backward integral for $P$, freeze $X$ at the left endpoint and $P$ at the right. The local error is again at most $Ch_k^2$ before replacing $X_{t_k}$ by $\wh X_k$. The terminal discrepancy is $O(\mesh)$, so backward iteration gives
\begin{equation}\label{eq:nodal}
 \sup_{k,t\in I_k}\left(|X_t-\wh X_k|+|P_t-\wh P_{k+1}|\right)
 +|X_T-\wh X_M|+|P_T-\wh P_M|\le C\mesh ,
\end{equation}
where $\sup_{k,t\in I_k}$ ranges over all cells and points in them. This proves \eqref{eq:E1}--\eqref{eq:E2}.

Put $a(t)=|\sigma_t|_4$, $a_k=\int_{I_k} a(t)\dd t$. Then $\sum a_k\le\sqrt T$ and
\begin{equation}\label{eq:diagonal}
 \sum_k a_k^2\le\sum_k h_k\int_{I_k}a(t)^2\dd t\le\mesh .
\end{equation}
Both continuous and discrete first state variations are uniformly bounded. The continuous one has oscillation at most $C(h_k+a_k)$ on $I_k$. Freezing the state and variation at the left endpoint in the integral for $U$ thus costs $C(h_k^2+h_k a_k)$, using $|D_x b(X_t,\sigma_t)|\le Ca(t)$. If $e_k=|U_{t_k}-\wh U_k|$, comparison using \eqref{eq:nodal} gives
\[
 e_{k+1}\le(1+Ch_k)e_k+C(\mesh+h_k)(h_k+a_k).
\]
In particular $\max e_k\le C\mesh$ and
$|U_t-\wh U_k|\le C(\mesh+a_k)$ on $I_k$.

For the terminal second derivative use
\begin{equation}\label{eq:2variation}
 D^2F(\mu)[\sigma,\sigma]
 =\av\left[U_T^\tr L_{xx}U_T+
 \int P_t^+\cdot\left(D_x^2b(X_t,\mu_t)[U_t,U_t]+2D_x b(X_t,\sigma_t)U_t\right)\dd\alpha(t)\right].
\end{equation}
This follows by pairing the second state variation from Lemma~\ref{lem:var} with the adjoint, in each time convention. In the grid expression the integrands can be written as ordinary time integrals with $\mu_t,\sigma_t$ unaveraged and the other factors frozen at grid values, by linearity in the kernels. Thus the discrepancy of the two integrals on cell $k$ is bounded by
$C(h_k+a_k)(\mesh+a_k)$. Indeed the difference in evaluation points costs at most $C\mesh(1+a(t))$ pointwise, and replacing $U_t$ costs at most $C(\mesh+a_k)(1+a(t))$. Summation and \eqref{eq:diagonal}, with the terminal estimate from $L\in C^3$, yield \eqref{eq:E3}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:depth}]
Every optimizer satisfies the layerwise bound in Lemma~\ref{lem:Euler}. Test the discrete problem with the cell average of a continuous optimizer. The entropy can only decrease by convexity. Conversely, test the continuous problem with the step extension of a discrete optimizer, preserving its entropy. This proves the value estimate by \eqref{eq:E1} without any stability assumption.

Now assume uniqueness and stability in continuous time. First we prove convergence for \emph{all} discrete optima $n=m^\tau$. Along any sequence with $\mesh\to0$, the step extensions form a minimizing sequence for the continuous problem. Compactness as in Lemma~\ref{lem:exist} and uniqueness give weak convergence of the joint measures to $m_t\dd t$. The corresponding continuous flows and adjoints converge uniformly, by the argument in Lemma~\ref{lem:compact}. In particular $\sup_{t,a}|g_{0,n,t}-g_{0,m,t}|/w_2(a)\to0$ by the field bounds. By \eqref{eq:E2} the same is true with $g_{\tau,n}$ in place of $g_{0,n}$. Since $n=\GG_\tau[n]$ and $m=\GG_0[m]$, \eqref{eq:interp} gives $D(n\mid m)\to0$. The sequential argument gives the assertion uniformly over the choices of $n$ and partitions of small mesh for this fixed law.

For small enough mesh Theorem~\ref{th:pl} applies at $m$ to $n$ for the \emph{continuous} problem. By \eqref{eq:E2} and \eqref{eq:interp},
\begin{equation}\label{eq:depthcontrols}
 \sqrt{D(n\mid\GG_0[n])}\le C\mesh,\qquad
 \sqrt{D(n\mid m)}+\|n-m\|_\BB\le C\mesh/\kappa .
\end{equation}
The second estimate uses \eqref{eq:PL} and \eqref{eq:CKP}. Also $J_0(n)-J_0(m)\le C\mesh^2/\kappa$. Returning to the potentials by Lemma~\ref{lem:var} yields
\begin{equation}\label{eq:pot}
 |g_{\tau,n,t}(a)-g_{0,m,t}(a)|\le C(\mesh/\kappa) w_2(a).
\end{equation}
In particular the reverse entropy in \eqref{eq:depth} obeys the same bound in square root.

It remains to compare the spectra on a common space. Take any unit $v\in L^2(\dd\pi\dd t)$ and use \eqref{eq:S} with the step extension $n$. Distinguish the pointwise map $S_n^{\rm ext}$ for the extension from the grid map $S_n^\tau$ on step functions. Set $\sigma=S_n^{\rm ext} v$ and $\eta=S_m v$. Then
\[
 \int|\sigma_t|_4^2\dd t+\int|\eta_t|_4^2\dd t\le C,\qquad
 \|\sigma-\eta\|_\BB\le C\mesh/\kappa .
\]
For the latter estimate apply \eqref{eq:interp} with $j=4$ to \eqref{eq:pot}. In the first term of \eqref{eq:S} use Cauchy--Schwarz with $w_4(\sqrt{\rho_n}-\sqrt{\rho_m})$ and $v_t$, where $\rho_n,\rho_m$ are the densities of $n_t,m_t$ relative to $\pi$. In the second term separate the density difference and the difference of the scalar integrals. The resulting pointwise bound is $C(\mesh/\kappa)\|v_t\|_{L^2(\pi)}$. Since $n$ is constant within each cell, $\bar\sigma=S_n^\tau\bar v$ on the grid. Cell averaging acts only on the terminal part of the quadratic form. The entropy part on the common space remains $\e\|v\|^2$. Now
\begin{align*}
 &\left|D^2F_\tau(n)[\bar\sigma,\bar\sigma]-D^2F_0(m)[\eta,\eta]\right|\\
 &\qquad\le C\mesh+C\|n-m\|_\BB+C\|\sigma-\eta\|_\BB
 \le C\mesh/\kappa
\end{align*}
by \eqref{eq:E3}, homogeneity and the second and third derivative bounds. Taking infima in \eqref{eq:common} shows $|\lambda(n)-\lambda|\le C\mesh/\kappa$ for every discrete optimum.

For sufficiently small mesh all these gaps are at least $\lambda/2$. If $n_1,n_2$ are two optima, \eqref{eq:pot} and \eqref{eq:interp} give $\sqrt{D(n_2\mid n_1)}\le C\mesh/\kappa$. Since $\min(1,\lambda(n_1))\ge\kappa/2$, decrease the mesh threshold until $C\mesh/\kappa\le c\kappa/2$ with $c$ from \eqref{eq:growth}. The lower growth bound at $n_1$ forces $D(n_2\mid n_1)=0$. This proves uniqueness and finishes the proof.
\end{proof}

\begin{corollary}[Openness at fixed time]\label{cor:open}
On laws supported in $K$ the set with a unique stable optimum is relatively open in the weak topology for each fixed time convention. It is dense for continuous time and for each sufficiently fine grid if $K$ is a product of closed boxes with nonempty interiors.
\end{corollary}
\begin{proof}
For laws tending to a good law, all minimizing kernels converge in $\BB$ to its optimum by Lemma~\ref{lem:compact}. The corresponding potentials converge uniformly after division by $w_2$, by the uniform trajectory convergence and the data Lipschitz bounds of $P^+\cdot b(X,a)/w_2(a)$. Thus the estimates for $S_m$ in the preceding proof give an $o(1)$ operator change. For the change in the averaging law in $D^2F$, the integrands are a uniformly bounded Lipschitz family on $K$ for bounded $\BB$ directions by the mixed third derivative bounds of Lemma~\ref{lem:var}. Weak convergence against such a family is uniform by a finite net. Hence \eqref{eq:common} gives convergence of gaps, and \eqref{eq:growth} excludes two distinct optima as before. For density, equal-weight empirical laws on interior points are weakly dense by finite partitions, rational approximation of weights and interior approximation of the points. Perturb just the features by arbitrarily small amounts using Theorem~\ref{th:main}.
\end{proof}

\begin{corollary}[Approximately optimal discrete trajectories]\label{cor:near}
In the stable unique case of Theorem~\ref{th:depth}, let $J_\tau(\nu)\le V_\tau+\delta$. For sufficiently small $\mesh,\delta$, with thresholds allowed to depend on the law, the step extension satisfies
\begin{equation}\label{eq:near}
 \sqrt{D(\nu\mid m)}
 +\sup_{x\in K_x}\max_{0\le k\le M}|X_k^{\tau,\nu}(x)-X_{t_k}^{0,m}(x)|
 \le C\left(\mesh/\kappa+\sqrt{\delta/\kappa}\right),
\end{equation}
where $K_x$ is the feature box. The trajectory estimate extends to linear interpolation of the grid values, uniformly over time.
\end{corollary}

\begin{proof}
We first localize $\nu$ around $n=m^\tau$. A cost bound gives an integrated fourth moment, with no uniform layer bound. For $j=1,2$ put $u_j(t)=\int w_j\dd\nu_t$. Jensen gives $\|u_j\|_{L^2(0,T)}\le C$. When comparing the continuous flow of the step extension with its grid flow, freezing the state at the left endpoint in cell $I_k$ costs at most
\[
 C\left(\int_{I_k}u_1\dd t\right)\left(\int_{I_k}u_2\dd t\right).
\]
The sum is $O(\mesh)$ by Cauchy--Schwarz and \eqref{eq:diagonal} after rescaling. Propagating these errors costs a factor at most $\exp(C\int u_2\dd t)$. Hence $|J_\tau(\nu)-J_0(\nu)|\le C\mesh$ since entropy is unchanged.

Along any sequence with $\mesh,\delta\to0$, the extensions are thus a minimizing sequence in continuous time. Lemma~\ref{lem:exist} and uniqueness give joint weak convergence to $m$ and convergence of terminal costs, hence $D(\nu\mid\pi)\to D(m\mid\pi)$. The log density $\log(m_t/\pi)$ is continuous in $(t,a)$ by the Gibbs formula and has at most linear growth. Its integral against $\nu$ converges by truncation and the integrated fourth moment. Therefore $D(\nu\mid m)\to0$. Equations \eqref{eq:pot} and \eqref{eq:tails} imply $|\log(n_t/m_t)|\le C(\mesh/\kappa)w_2$, so $D(\nu\mid n)\to0$ as well.

Since $\min(1,\lambda(n))\ge\kappa/2$, the sequential argument places all such $\nu$ within $\sqrt{D(\nu\mid n)}\le c\kappa/2$ for sufficiently small mesh and tolerance. Uniform local growth \eqref{eq:growth} in the discrete problem gives $D(\nu\mid n)\le C\delta/\kappa$. Use the identity
\[
 D(\nu\mid m)=D(\nu\mid n)+D(n\mid m)
     +\int\log(n_t/m_t)\dd(\nu_t-n_t)\dd t .
\]
The last term has absolute value at most $C(\mesh/\kappa)\sqrt{\delta/\kappa}$ by \eqref{eq:CKP}. This proves the entropy bound using \eqref{eq:depth}. Lemma~\ref{lem:var} and \eqref{eq:CKP} bound the change from $X^{0,\nu}$ to $X^{0,m}$ by $C\sqrt{D(\nu\mid m)}$ uniformly in time. The preceding grid error estimate gives \eqref{eq:near}. Linear interpolation costs at most an additional $C\mesh$ by time Lipschitz continuity of $X^{0,m}$.
\end{proof}

\section{What population geometry permits the worst rate?}\label{sec:pop}
There are two ways the expectation in \eqref{eq:main} could be large. A very rare sample could give an extremely small gap, or many samples could select a minimizer from a family that is flat in the population problem. We first control the reciprocal on atypical samples. We then bound its leading order by the lengths of finitely many sets of directional derivatives.

Consider a triangular array satisfying Theorem~\ref{th:main} in each row. The labels are deterministic. Assume $\sup_N N^{-1}\sum_{i=1}^N I_i<\infty$. Suppose the mean laws $\bar\gamma_N=\E\gamma_N$ converge weakly to $\gamma$ in $K$. Let $\tau_N$ be a deterministic sequence with $\mesh_N\le h_*$, either a fixed grid $\tau_\circ$ or a sequence with mesh tending to zero, in which case $\tau_\circ=0$. This includes continuous time throughout. Call $(\tau_\circ,\gamma)$ the population problem, and put $R_N=\lambda_{\tau_N}(\gamma_N)^{-1}$.

Use the fields $\psi_j$ of Corollary~\ref{cor:net}. Let $\mathcal S$ be the set of \emph{individual} population minimizers with zero gap, and define
\begin{equation}\label{eq:projsets}
 \mathcal S=\{m\in\argmin J_{\tau_\circ}:\lambda(m)=0\},\qquad
 a_j(m)=\int p_m\cdot\psi_j\dd\gamma,\qquad
 E_j=a_j(\mathcal S)\subset\R .
\end{equation}
In particular, two distinct stable minimizers do not by themselves make $\mathcal S$ nonempty. Write $|E_j|$ for Lebesgue measure on the line.

\begin{theorem}[Population projections]\label{th:pop}
For the array above, the following conclusions hold.
\begin{enumerate}
 \item For every weakly open neighborhood $\mathcal U$ of $\gamma$ there are $C,c>0$ such that, for all sufficiently large $N$,
 \begin{equation}\label{eq:rare}
 \E[R_N\mathbf1_{\{\gamma_N\notin\mathcal U\}}]\le Ce^{-cN}.
 \end{equation}
 \item The sets $E_j$ are compact and
 \begin{equation}\label{eq:projection}
  \limsup_{N\to\infty}\frac{\E R_N}{\sqrt N}
    \le C\sum_{j=1}^J |E_j| .
 \end{equation}
 The constant may also depend on the uniform bound on average Fisher information.
 \item If every population minimizer is stable, then $\sup_N\E R_N<\infty$. If the population minimizer is also unique, then $R_N\to1/\lambda_{\tau_\circ}(\gamma)$ in $L^1$.
\end{enumerate}
\end{theorem}

\begin{corollary}[Size of the singular set]\label{cor:size}
If $\mathcal S$ has zero one-dimensional Hausdorff measure in the norm of $\BB$ for $\tau_\circ$, then $\E R_N=o(\sqrt N)$. In particular this holds for a countable set of singular minimizers, including a unique minimizer of zero gap.
\end{corollary}
\begin{proof}
By \eqref{eq:smoothw} each $a_j$ is Lipschitz on the population minimizers for the $\BB$ norm. Cover $\mathcal S$ by sets of arbitrarily small total diameter. Their images cover $E_j$ with total diameter bounded by the same sum times the Lipschitz constant. Now apply \eqref{eq:projection}.
\end{proof}
A positive limsup thus requires at least one projection of positive length. We do not claim that this condition suffices.

\subsection{Atypical samples and convergence of optimizers}
\begin{proof}[Proof of Theorem~\ref{th:pop}, parts 1 and 3]
For a data direction $G=G^j$ from the proof of Theorem~\ref{th:main} write $D_G V=DV\cdot G$ and $S=\sum_i S_i$ as in \eqref{eq:ibp}. For any nonnegative smooth weight $\zeta$ bounded by one on the data box, the same proof gives
\begin{equation}\label{eq:weighted}
 \E[-\zeta D_A^2 V[G,G]]
 \le \E\left[\zeta (D_G V) S+\zeta DV\cdot(DG)G+(D_G\zeta)D_G V\right].
\end{equation}
Indeed the additional term comes from differentiating $\zeta$. For fixed $N$ one can pass to the limit on the right by almost everywhere convergence of the mollified first derivatives and dominated convergence, using the bounds in \eqref{eq:ibp}. We have $|D_G V|+|DV\cdot(DG)G|\le C$, $\E S=0$ and $\E S^2\le CN$.

Take finitely many smooth real test functions $f^1,\ldots,f^k$ on a neighborhood of $K$ such that, writing $z(\eta)=(\int f^j\dd(\eta-\gamma))_{j=1}^k$, the condition $|z(\eta)|<2a$ implies $\eta\in\mathcal U$ for some $a>0$. This follows from the definition of weak convergence and uniform smooth approximation. Choose $\zeta$ as a smooth function of $z(\gamma_N)$, zero for norm at most $a$ and one for norm at least $2a$. Then $|D_G\zeta|\le C_{\mathcal U}$ by the $1/N$ factor in each derivative. Both $\zeta$ and its derivative vanish off $A_N=\{|z(\gamma_N)|\ge a\}$. Since $z(\bar\gamma_N)\to0$, Hoeffding's inequality for independent bounded summands \cite[Theorem 2]{Hoeffding} and a union bound give $\Prob(A_N)\le Ce^{-cN}$ for large $N$. Multiply \eqref{eq:key} by $\zeta$ and apply \eqref{eq:weighted} to each direction. The resulting upper bound is
\[
 C_{\mathcal U}\left(\Prob(A_N)+\sqrt{N\Prob(A_N)}\right).
\]
This proves \eqref{eq:rare} after decreasing $c$. The same concentration argument gives $\gamma_N\to\gamma$ weakly in probability.

We record a deterministic consequence of Sections~\ref{sec:calc} and \ref{sec:depth}. If $\eta_N\to\gamma$ weakly and $n_N$ is any optimizer at $(\tau_N,\eta_N)$, every subsequence has a further subsequence converging in $\BB$ to a population optimizer $m$, with
\begin{equation}\label{eq:joint}
 \sup_K |p_{n_N}-p_m|\to0,\qquad \lambda(n_N)\to\lambda(m).
\end{equation}
Here $p$ denotes the initial adjoint. For a fixed time convention this is Lemma~\ref{lem:compact} and the spectral comparison in Corollary~\ref{cor:open}, performed along the subsequence without requiring uniqueness. For vanishing mesh use step extensions. The uniform value error and \eqref{eq:E1} make them minimizing up to $O(\mesh_N)$ for the continuous problem at $\eta_N$. Weak compactness and comparison with every fixed competitor give a population optimum in the limit. The continuous states and adjoints converge uniformly along this subsequence as in Lemma~\ref{lem:compact}. Nodal consistency gives the first claim in \eqref{eq:joint}, since at the initial time
\[
 |P_0-\wh P_0|\le |P_0-\wh P_1|+h_0\|\wh A_0\||\wh P_1|\le C\mesh_N
\]
for the continuous and discrete adjoints of the same step control. For the potentials, the quadrature error in \eqref{eq:E2} and the change in the data law both vanish uniformly after division by $w_2$, using the equicontinuity argument of Corollary~\ref{cor:open}. The Gibbs identities give strong convergence in $\BB$. Apply \eqref{eq:E3} and the comparison of $S_{n_N}$ and $S_m$ from Theorem~\ref{th:depth}, now with an $o(1)$ error from the potentials. The remaining change in the averaging law is uniform on unit directions as in Corollary~\ref{cor:open}. This proves the second assertion in \eqref{eq:joint}.

Finally, if every population optimum is stable, there are a neighborhood $\mathcal U$ of $\gamma$, a number $b>0$ and an $N_0$ such that every optimizer for $\eta\in\mathcal U$ and $N\ge N_0$ has gap at least $b$. Otherwise \eqref{eq:joint} along a contradicting sequence gives a population optimizer with zero gap. Empirical uniqueness holds almost surely separately for each $N$, so $R_N\le1/b$ on this neighborhood up to a null set. Use \eqref{eq:rare} outside it and Theorem~\ref{th:main} for the finitely many smaller sizes. With uniqueness at the limit, \eqref{eq:joint} gives convergence in probability of the reciprocals. Boundedness on the neighborhood and \eqref{eq:rare} on its complement give $L^1$ convergence.
\end{proof}

\subsection{Localization in the directional derivative}
\begin{proof}[Proof of Theorem~\ref{th:pop}, part 2]
For the population problem the optimizer set is compact by Lemma~\ref{lem:compact}. The spectral comparison in Corollary~\ref{cor:open} gives continuity of the individual gap on that set. Hence $\mathcal S$ is compact, and \eqref{eq:smoothw} gives compactness of each $E_j$.

Fix $\beta>0$. For each $j$ take $\chi_j\in C_c^\infty(\R)$ with $0\le\chi_j\le1$, equal to one on an open neighborhood of $E_j$, and with $\int\chi_j\le |E_j|+\beta$. Such functions exist by outer regularity and compactness. Use $\chi_j=0$ for the empty set. Put $\Phi_j(v)=\int_{-\infty}^v\chi_j(w)\dd w$.

For a single field write $G=G^j$, $S=\sum_i S_i$ as in \eqref{eq:ibp}, and $u_\eta=DV_\eta\cdot G$, using the mollification from Section~\ref{sec:sample}. The divergence of $fG\Phi_j(u_\eta)$ integrates to zero. The chain rule gives
\begin{align*}
 \E[-\chi_j(u_\eta)D^2V_\eta[G,G]]
  &=\E\big[\Phi_j(u_\eta)S
       +\chi_j(u_\eta)DV_\eta\cdot (DG)G\big]\\
  &\le C\sqrt N (|E_j|+\beta)+C.
\end{align*}
The estimate uses only $\|\Phi_j\|_\infty\le |E_j|+\beta$, $\E S^2\le CN$ and the bounds on first derivatives. In particular it is uniform in the steepness of the cutoffs. Semiconcavity gives a uniform lower bound on the integrand on the left. For fixed $N$ the mollified derivatives converge at Alexandrov points. By Fatou, adding the bounded term $C_j$ from the definition of $B_j$ gives
\begin{equation}\label{eq:localize}
 \E[\chi_j(DV\cdot G^j) B_j]\le C\sqrt N (|E_j|+\beta)+C .
\end{equation}

There are a weak neighborhood $\mathcal U_\beta$ of $\gamma$, a number $s_\beta>0$ and $N_\beta$ such that for all $N\ge N_\beta$, all laws $\eta\in\mathcal U_\beta$ and every optimizer $n$ at $(\tau_N,\eta)$,
\begin{equation}\label{eq:allcut}
 \lambda(n)<s_\beta\quad\Longrightarrow\quad
 \chi_j\left(\int p_n\cdot\psi_j\dd\eta\right)=1
 \quad\text{for every }j.
\end{equation}
Otherwise take a sequence with $N\to\infty$, $\eta\to\gamma$ and $\lambda(n)\to0$ violating the conclusion for a fixed $j$, possible by finiteness. Equation \eqref{eq:joint} gives a subsequential limit $m\in\mathcal S$ and uniform convergence of the adjoints. The argument of $\chi_j$ then tends to $a_j(m)\in E_j$, a contradiction. If $\mathcal S$ is empty, the same compactness argument excludes such small gaps altogether.

For empirical laws the arguments of the cutoffs in \eqref{eq:allcut} are $DV\cdot G^j$ almost surely by \eqref{eq:contact1}. On $\{\gamma_N\in\mathcal U_\beta\}$, empirical uniqueness and \eqref{eq:key} give
\[
 R_N\le \max\{s_\beta^{-1},q_*^{-1}\}
       +b_*^{-2}\sum_j \chi_j(DV\cdot G^j)B_j .
\]
Each summand is nonnegative. Use \eqref{eq:localize} on the whole probability space and \eqref{eq:rare} outside the neighborhood. Divide by $\sqrt N$, let $N\to\infty$ first, and then let $\beta\downarrow0$. This proves \eqref{eq:projection}.
\end{proof}

\begin{remark}\label{rem:arc}
A differentiable curve of population minimizers can make the sets in \eqref{eq:projsets} quite explicit. Suppose the curve lies in $\mathcal S$ and has a $\BB$ derivative $rm$ at $m$ with $0\ne r\in\HH_m$ and $Q_m(r)=0$. The derivative of $a_j$ along the curve is $\int w_{m,r}\cdot\psi_j\dd\gamma$ by Lemma~\ref{lem:var}. Corollary~\ref{cor:net} applied to $r/\|r\|$ makes it nonzero for some $j$. By continuity the corresponding $E_j$ contains a nondegenerate interval. This applies to the rotation orbit of Section~\ref{sec:sharp} and the scalar tilts of Appendix~\ref{sec:scalar}.
\end{remark}

\section{Sharpness with a tanh field and squared loss}\label{sec:sharp}
A continuous symmetry of the population law can produce an entire circle of minimizers. For this to give a small empirical Hessian gap we need two estimates. First, the rotation must move \emph{every} optimizing control by a definite amount to first order. Otherwise the orbit could collapse to a point. Second, we must control a sample fluctuation uniformly over the optimizer selected from the same data. We prove both estimates with one fixed choice of the prior, target and feature density.

\subsection{The model and a transverse excursion}
Set $d=l=3$, $p=7$, $T=2$, $\e=1$ and
\begin{equation}\label{eq:tanh}
 b(x,a)=a_0\tanh(a_1\cdot x+a_2),\qquad L(x,y)=|x-y|^2,\qquad y=Y e_3 .
\end{equation}
Here $e_3$ is the third coordinate vector and $Y>0$ is a target magnitude to be fixed. This field satisfies Assumption~\ref{ass:model} and the discrimination property in \cite{DD}. Indeed, if $\E[b(X,a)\cdot Z]=0$ for all $a$, varying $a_0$ shows that each finite signed measure $A\mapsto\E[Z_i\mathbf1_{\{X\in A\}}]$ annihilates all biased tanh ridge functions. Zero slopes give zero total mass. Taking slopes tending to infinity in any direction, with the bias scaled to fix the threshold, gives zero half-space masses at all continuity points of the projected measure by dominated convergence. Thus all one-dimensional projections vanish. Uniqueness of Fourier transforms gives the zero measure, proving $\E[Z\mid X]=0$.

Start from a joint law on $w=(A,B,c)\in\R^3\times\R^3\times\R$ with density proportional to $\exp(-|w|^2-|w|^4)$. Let $\pi_s$ be its image under the invertible map
\begin{equation}\label{eq:scale}
 a_0=(A_1/s,A_2/s,A_3),\qquad a_1=(B_1,B_2,sB_3),\qquad a_2=sc,
 \qquad 0<s\le1/2 .
\end{equation}
The unscaled negative log density has Hessian at least $(2+4|w|^2)I$, so the scaled prior meets Assumption~\ref{ass:model} for each fixed $s$. It is invariant under simultaneous rotations of $a_0,a_1$ about $e_3$. The scaling allows the control to move horizontally from the origin at a bounded cost while making axial motion from the axis expensive.

\begin{lemma}\label{lem:excursion}
One can fix $Y,s$, an input radius $\rho>0$ and a number $b_1>0$ so that, for every feature law supported in the ball of radius $\rho$ about zero with label $Y e_3$, every optimal control $m$ satisfies
\begin{equation}\label{eq:excursion}
 X_t^m(0)=(U_t,z_t)\in\R^2\times\R,\qquad H(m):=\sup_t|U_t|\ge b_1.
\end{equation}
This holds in continuous time and on every grid of mesh at most $1/4$, taking the supremum over all nodes in the latter case.
\end{lemma}

\begin{proof}
First test the cost at the origin. Use two successive product laws in the unscaled variables, with independent uniform coordinates. Take each unspecified interval to be $[-1,1]$. Each law has finite entropy relative to the joint reference law since the latter has a positive continuous density on the box. Applying \eqref{eq:scale} to both laws and the reference preserves these entropies. Switch at time one or the first grid node at or after one. The two durations belong to $[1,5/4]$ and $[3/4,1]$ respectively.

In the first phase let $A_1,c$ be uniform on $[1,2]$ and $B_1$ on $[-1/4,1/4]$. Since $A_2,A_3$ are centered and independent of the activation, the state from zero is $(u,0,0)$. Its first velocity component, or Euler slope, equals
\[
 \E\left[A_1\,\frac{\tanh(B_1u+sc)-\tanh(B_1u)}{s}\right].
\]
The subtracted term has zero expectation by symmetry. The slope is positive and at most four, so $0\le u\le5$. Both arguments lie in $[-9/4,9/4]$. The slope is therefore at least $b_2=1/\cosh^2(9/4)>0$ by the mean value theorem. At the switch $u\ge b_2$.

In the second phase let $A_3,B_1$ be uniform on $[1,2]$ and $B_3,c$ on $[0,1]$. Now $A_1,A_2$ are centered and independent of the activation. The transverse state stays fixed, and the axial slope is between $\tanh(b_2)$ and two as long as $z\ge0$. Thus $b_3=(3/4)\tanh(b_2)\le z_T\le2$. With $D_*$ a uniform upper bound on the integrated entropy of the competitor, its cost at zero is at most
\[
 Y^2+29+D_*-2Y b_3 .
\]
Choose $Y$ large enough that this is at most $Y^2-6$, uniformly in $s$ and the grid.

For any control $\nu$ of entropy at most $Y^2$ relative to $\pi_s$, write $\wt\nu$ for its pullback under \eqref{eq:scale}. The entropy inequality in unscaled variables gives
$\int\!\int (1+|w|^2)\dd\wt\nu_t\dd\alpha(t)\le C_Y$ independently of $s$. Write $H=H(\nu)$ for the transverse excursion from zero. Since $|\tanh v|\le|v|$, the absolute axial slope is bounded by
\[
 K_t\big[H+s(1+|z_t|)\big],\qquad
 K_t=C\int(1+|w|^2)\dd\wt\nu_t .
\]
Indeed the activation argument is $(B_1,B_2)\cdot U_t+s(B_3z_t+c)$ and the axial output weight is $A_3$. Gronwall, or iteration using $\prod_k(1+s h_k K_k)\le\exp(s\int K_t\dd\alpha)$, gives $\sup_t|z_t|\le C'_Y(H+s)$ uniformly in $s$. Fix $s$ so small that $C'_Y s\le1/(2Y)$.

For this fixed model, Lemma~\ref{lem:var} and the entropy moment bound give a common Lipschitz bound for the terminal loss on the unit input ball over all controls of entropy at most $Y^2$. This includes the competitor. Choose $\rho$ so that within this radius the loss differs by at most one from its value at zero for each such control. For any supported law the competitor has cost at most $Y^2-5$. Every optimizer therefore has entropy below $Y^2$ and squared loss at zero at most $Y^2-4$. Expanding the square gives $z_T\ge2/Y$, and hence
\[
 H(m)\ge 2/(Y C'_Y)-s\ge 3/(2Y C'_Y).
\]
This fixes all constants before sampling or choosing the grid.
\end{proof}

\subsection{A rotation of the optimizing control}
Fix the parameters from Lemma~\ref{lem:excursion} and choose a radial probability law $P$ with a $C_c^\infty$ density supported in the input ball, for instance a normalized smooth radial bump. Write $P_N$ for its empirical law, with the label always fixed at $Y e_3$. In this section $Pq=\int q\dd P$ for a test function $q$ and $P$ without a time subscript denotes a feature law. Let $R_\theta$ be rotation through angle $\theta$ about $e_3$, and set
\[
 \mathcal R_\theta a=(R_\theta a_0,R_\theta a_1,a_2),\qquad
 m^\theta_t=(\mathcal R_\theta)_\# m_t .
\]
For both dynamics the field in \eqref{eq:tanh} gives
\begin{equation}\label{eq:rot}
 X^{m^\theta}_t(x)=R_\theta X^m_t(R_{-\theta}x).
\end{equation}
Put $f_m(x)=|X_T^m(x)-Y e_3|^2$ and
$q_m(x)=\left.\partial_\theta^2 f_m(R_{-\theta}x)\right|_{\theta=0}$.

\begin{lemma}\label{lem:orbit}
Let $m$ be any optimizer for a feature law $P'$ supported in the input ball, with the fixed label. The angular score $r=\left.\partial_\theta\log(\mathrm dm^\theta_t/\mathrm d\pi_s)\right|_0$ belongs to $\HH_m$, and
\begin{equation}\label{eq:angular}
 \|r\|_{\HH_m}\ge c,\qquad Q_m(r)=P'q_m,\qquad Pq_m=0.
\end{equation}
All constants are uniform for the time conventions in Lemma~\ref{lem:excursion}.
\end{lemma}
\begin{proof}
By invariance of $\pi_s$ the rotated density is proportional to
$\exp(-g_{m,t}(\mathcal R_{-\theta}a))$ with the original normalizer. Its first two log derivatives in $\theta$ are bounded by $C(1+|a|^3)$ by \eqref{eq:gder}. The density itself is bounded by $C\exp(C|a|)$. Consequently the curve is twice differentiable in $\BB$, with first derivative $rm$ at zero. Differentiating the mass constraint gives centering, and the uniform tails give square integrability. Differentiating \eqref{eq:rot} at $x=0$ gives a vector of length $|U_t|$. Lemma~\ref{lem:var} and \eqref{eq:Bembed} now imply
\[
 b_1\le H(m)\le C\|rm\|_\BB\le C'\|r\|_{\HH_m}.
\]

Write $\ddot m$ for the second kernel derivative at zero. Direct differentiation of the entropy and the terminal cost is justified by the same bounds and gives
\begin{align*}
 \left.\frac{\mathrm d^2}{\mathrm d\theta^2}J(m^\theta)\right|_0
 &= D^2F(m)[rm,rm]+\|r\|_{\HH_m}^2\\
 &\quad+\int\!\!\int
 \left(g_{m,t}+1+\log\frac{\mathrm dm_t}{\mathrm d\pi_s}\right)
                   \dd\ddot m_t\dd\alpha(t).
\end{align*}
The last term vanishes since the Gibbs identity makes the factor constant in $a$ and $\ddot m_t$ has mass zero. Thus the derivative equals $Q_m(r)$. On the other hand entropy is invariant along the orbit, and \eqref{eq:rot} gives $J(m^\theta)-J(m)=P'[f_m(R_{-\theta}\cdot)-f_m]$. This proves the second identity in \eqref{eq:angular}. For each frozen control, radial symmetry makes $P[f_m(R_{-\theta}\cdot)]$ constant in $\theta$, proving the last one.
\end{proof}

In particular every population optimizer belongs to a circle of distinct population optimizers. Indeed its orbit has constant cost and a nonzero transverse state at some time by \eqref{eq:excursion}, so no rotation through an angle strictly between zero and $2\pi$ can fix it. Lemma~\ref{lem:orbit} with $P'=P$ gives a nonzero null direction at every point of the circle. By Remark~\ref{rem:arc} some population projection $E_j$ contains an interval for each fixed sufficiently fine grid and in continuous time.

\subsection{Uniform control of the empirical fluctuation}
\begin{proof}[Proof of Theorem~\ref{th:sharp}]
For an empirical optimum $m$, \eqref{eq:angular} and the Rayleigh quotient give
\begin{equation}\label{eq:empiricalorbit}
 0\le\lambda_\tau(\gamma_N)\le\lambda(m)
 \le C|(P_N-P)q_m|.
\end{equation}
Since $m$ depends on the observations, an estimate for one fixed function would be insufficient.

On a fixed cube $[-R,R]^3$ containing the ball, the $C^3$ norms of $q_m$ are uniformly bounded over the samples and grids. Indeed for this particular field,
$|D_x^j b(x,a)|\le C_j(1+|a|^{j+1})$ for $j\le5$. The sixth parameter moment is uniformly bounded at each layer by Lemma~\ref{lem:exist}. The state derivative recursion in Lemma~\ref{lem:var}, applied only to initial coordinates, therefore extends to order five. At each order the forcing consists of bounded lower derivatives multiplied by spatial derivatives of the averaged field, so the same linear estimate applies. Thus $f_m$ has bounded derivatives through order five on a ball containing the cube and its rotations. Two derivatives are used by the definition of $q_m$.

Here is a uniform bound using only rectangular sets. For $\varnothing\ne I\subseteq\{1,2,3\}$ write $A_I(t)=\{x:x_i\ge t_i,\ i\in I\}$ and let $v_I(t)$ have entries $t_i$ on $I$ and $-R$ elsewhere. Repeated use of the fundamental theorem of calculus from the lower corner $v_\varnothing$ gives
\[
 q_m(x)=q_m(v_\varnothing)+
 \sum_{\varnothing\ne I\subseteq\{1,2,3\}}
 \int_{[-R,R]^I}\mathbf1_{A_I(t)}(x)\,
 (\partial_I q_m)(v_I(t))\dd t_I ,
 \qquad \partial_I=\prod_{i\in I}\partial_{x_i}.
\]
Consequently the right side of \eqref{eq:empiricalorbit} is at most a constant times
\[
 Z_N=\sum_{\varnothing\ne I\subseteq\{1,2,3\}}
       \int_{[-R,R]^I}|(P_N-P)(A_I(t))|\dd t_I .
\]
This random variable no longer depends on the control or grid. Let $V_R=(1+2R)^3-1$ be the total volume of the seven integration domains. For a fixed rectangle $A$ and $\Delta_A=|(P_N-P)(A)|$, Hoeffding's inequality \cite{Hoeffding} gives
\[
 \Prob\{\exp(N\Delta_A^2)>v\}\le 2v^{-2}\quad(v\ge1),
 \qquad \E\exp(N\Delta_A^2)\le 1+\int_1^\infty 2v^{-2}\dd v=3.
\]
Apply Jensen's inequality for $u\mapsto\exp(Nu^2)$ to the normalized volume measure on the disjoint union of the domains. By Tonelli this gives $\E\exp(N Z_N^2/V_R^2)\le3$. Since $\lambda_\tau(\gamma_N)\le C Z_N$, this proves the exponential estimate in \eqref{eq:sharpmom} and hence $\E[\lambda_\tau(\gamma_N)^2]\le C/N$.

Restrict to $\mesh\le\min(1/4,h_*)$. Theorem~\ref{th:main} gives the upper bound on the reciprocal moment. Jensen's inequality and the second moment just proved give the matching lower bound. Apply Markov's inequality to the reciprocal and to the exponential in \eqref{eq:sharpmom}, assigning probability $\delta/2$ to each tail. This gives \eqref{eq:sharpconf}.
\end{proof}
The upper bound $CZ_N$ holds simultaneously over the grids. The reciprocal estimate in Theorem~\ref{th:main} holds for each grid separately. On the event in \eqref{eq:sharpconf}, Theorem~\ref{th:pl} gives the same two-sided bounds up to constants for the best local PL coefficient.

\section{Two limitations of fixed-horizon genericity}\label{sec:boundaries}
\begin{example}[One large Euler step]\label{ex:coarse}
There is a model satisfying Assumption~\ref{ass:model} for which a single Euler layer has two distinct global minimizers for every feature in an open interval.
\end{example}
\begin{proof}
Take the scalar prior, $R$ and $T=\e=1$ of Appendix~\ref{sec:scalar}. For $N=1$ use $b(x,a)=c(x)a$ and a terminal loss $L(z)$ independent of the label. For fixed $x$ and $u=c(x)>0$ the one-layer problem reduces to minimization over the terminal feature $z$ of
\[
 D(x,u,z)=R((z-x)/u)+L(z).
\]
Choose a smooth compactly supported cutoff $0\le\chi\le1$ equal to one near $[0,2]$. Let $L(z)=\chi(z)((z-1)^2(z-2)^2-R(z))$. At $(x,u)=(0,1)$ the objective is a convex combination of the polynomial and $R$. It vanishes only at $1,2$, both nondegenerate minima. The implicit function theorem yields smooth local minimizers $z_1(x,u),z_2(x,u)$ near them. They contain all global minima for nearby $(x,u)$. Coercivity is uniform there, and the base objective has a positive gap off fixed small neighborhoods on the resulting compact set. The $u$-derivatives of the two critical values at the base point are $-R'(1)$ and $-2R'(2)$, which differ by strict convexity and $R'(0)=0$. Applying the implicit function theorem to their difference gives a smooth $c(x)$ near zero with $c(0)=1$ along which the values agree. Extend it to a positive smooth function with bounded derivatives by a cutoff to one on a slightly larger interval inside its domain. The field meets the growth bounds, and the two distinct terminal features require distinct tilt controls.
\end{proof}

\begin{example}[Optimal tails without discrimination]
A continuous optimum can have nonunique optimal continuations at strictly positive times under Assumption~\ref{ass:model}.
\end{example}
\begin{proof}
Start the state $(s,z)$ at $(0,0)$ with $T=4$, a radial prior proportional to $\exp(-|a|^2-|a|^4)$ in $\R^2$ and
\[
 b((s,z),a)=\left(\frac{a_1^2}{1+a_1^2},\,\psi(s)\tanh a_2\right),\qquad
 L((s,z),y)=\frac{1}{1+z^2}.
\]
Here $\psi$ is smooth, takes values in $[0,1]$, vanishes for $s\le1$ and equals one for $s\ge2$. These functions satisfy the bounds. A constant control given by the prior conditioned on a small ball about $(3,1)$ has finite entropy and yields $z_T>0$. Hence for small fixed $\e>0$ the minimum is below one, and every minimizer has $z_T\ne0$. Reflecting $a_2$ preserves entropy and the clock $s$, and changes the sign of $z_T$. Before time one, $s_t\le t$ and $z_t=0$ for both controls. Their restrictions from any such positive time are optimal by concatenation and have different endpoints. This example does not satisfy discrimination, since the second velocity vanishes on a half-space.
\end{proof}

\section{Conclusion}
The finite set of initial adjoint tests connects curvature of the optimal control to derivatives in the observations. This yields an expected reciprocal gap of order at most $\sqrt N$ without imposing a population margin. The projections of the singular population optima identify an obstruction to improving that rate. A countable singular set always permits an improvement under the hypotheses of Theorem~\ref{th:pop}. In the tanh example, a circle of optimal controls produces a projection containing an interval, and the sample fluctuation along the circle realizes the square-root order.

The two depth estimates answer different questions. The sampling estimate holds on each sufficiently fine deterministic grid, with a mesh threshold common to the whole data box. Tracking the actual continuum optimizer additionally requires localization. A competing minimum can have almost the same value even when the preferred minimum has a large Hessian gap. This is why the approximation theorem permits the threshold to depend on the law.

The PL estimate controls optimization near an optimum. It leaves open the probability that a training algorithm enters that neighborhood. The sharp example uses a specific input symmetry and parameter scaling. Determining rates for isolated singular optima, obtaining useful constants as the temperature decreases or dimension grows, and transferring these estimates to finite-width networks remain open problems.

\appendix
\section{An exact scalar example at every depth}\label{sec:scalar}
The example of Section~\ref{sec:sharp} uses rotation symmetry and a discriminating neural field. A second mechanism is available in one dimension. Translation reduces the optimization to a scalar problem, and a choice of the loss makes the population objective flat on an interval. In this model the discrete and continuous gaps agree exactly.

\begin{proposition}\label{prop:scalar}
There is a fixed one-dimensional model satisfying Assumption~\ref{ass:model}, a fixed $C_c^2$ feature density and a deterministic sequence of bounded labels such that, for independent draws from that density and all sufficiently large $N$,
\[
 \Prob\{c/\sqrt N\le\lambda_\tau(\gamma_N)\le C/\sqrt N\}\ge c.
\]
This holds for every partition and continuous time. In particular the expected reciprocal gap is of order $\sqrt N$ in this example.
\end{proposition}

\subsection{Scalar reduction and the exact gap}
Take $T=\e=1$, $b(x,a)=a$ and $\pi(\dd a)\propto e^{-a^2-a^4}\dd a$ in dimension one. Define
\[
 \Lambda(p)=\log\int e^{pa}\dd\pi(a),\qquad
 R(z)=\sup_p(pz-\Lambda(p)).
\]
The function $\Lambda$ is smooth with strictly positive second derivative, the variance under the tilt. Its derivative maps onto $\R$ since $\pi$ has unbounded support on both sides. A finite upper limit of $\Lambda'$ at $+\infty$ would contradict the lower bound obtained by integrating over a more distant interval, and similarly at $-\infty$. Hence $R$ is smooth, $R''>0$, $R(0)=0$ and $R$ is coercive. Write $m_z$ for the constant kernel with density $\exp(R'(z)a-\Lambda(R'(z)))$ relative to $\pi$.

For a control with displacement $z=\int a\dd\nu_t\dd\alpha(t)$,
\[
 D(\nu\mid\pi)=R(z)+D(\nu\mid m_z).
\]
The state ends at $x+z$ for every time convention. Thus the controls minimizing $J$ are exactly the $m_z$ minimizing the scalar function
\begin{equation}\label{eq:BN}
 B_N(z)=R(z)+N^{-1}\sum_i L(x_i+z,y_i).
\end{equation}
At such a point let $A=N^{-1}\sum_i L_{xx}(x_i+z,y_i)$. The second variation is
\[
 Q_{m_z}(r)=\|r\|^2+A\left(\int (a-z)r_t(a)\dd m_z(a)\dd\alpha(t)\right)^2 .
\]
The squared norm of the centered vector $a-z$ equals $\Lambda''(R'(z))=1/R''(z)$. The operator is the identity plus a rank-one term. It follows exactly that
\begin{equation}\label{eq:rank}
 \lambda(m_z)=\min\{1,B_N''(z)/R''(z)\}.
\end{equation}
Also $\II(m_z)=|B_N'(z)|^2$ for \emph{all} $z$, by differentiating the log density ratio in $a$. If $B_N''(z_*)>0$ at a minimizer, the ratio of dissipation to cost gap along $m_z$ tends to $2B_N''(z_*)$ as $z\to z_*$.

\subsection{A compact feature density and a flat interval}
Let $x_i$ be iid copies of $X$ with density $f(s)=c_f(s_+)^3\chi(s)$, where $\chi$ is a nonnegative smooth cutoff equal to one on $[0,2]$ and zero outside $(-1,3)$, and $c_f$ normalizes $f$. Then $f\in C_c^2$. Take a smooth $0\le\omega\le1$ supported inside $(-1/2,1/2)$ and equal to one precisely on $[-1/4,1/4]$. Set
\[
 G=-\omega R,\qquad W_0=G^{(4)}/(6c_f).
\]
For $z\ge-1$, whenever $s\ge0$ and $W_0(z+s)\ne0$ we have $s<2$. Four integrations by parts, using compact support, give
\[
 \E W_0(X+z)=\tfrac16\int_z^\infty(w-z)^3 G^{(4)}(w)\dd w=G(z).
\]
Choose a smooth $\beta$ in $[0,1]$ equal to one on $(-\infty,-3/4]$ and zero on $[-1/2,\infty)$. Put $W=W_0+M\beta$ with $M\Prob(X\le1/4)>\|W_0\|_\infty+1$. For $z\le-1$ this ensures $\E W(X+z)>1$. For $z\ge-1$ the function
\[
 B(z)=R(z)+\E W(X+z)=(1-\omega(z))R(z)+M\E\beta(X+z)
\]
is nonnegative. It vanishes precisely on $[-1/4,1/4]$, since the last expectation vanishes there and $R(z)>0$ for $z\ne0$.

Let $y_i=(-1)^i$ and
\[
 L(w,y)=W(w)+p(y)q(w)
\]
where $p,q$ are smooth and compactly supported, $p(\pm1)=\pm1$, and $q(w)=w^3$ on $[-1,4]$. This is a single smooth bounded loss satisfying Assumption~\ref{ass:model}. The law with independent balanced labels has population objective $B$. For odd $N$ the deterministic imbalance has size $1/N$ in the average.

\subsection{Curvature of the selected minimizer}
\begin{proof}[Proof of Proposition~\ref{prop:scalar}]
On $[-1,1]$ put
\[
 \begin{gathered}
 Y_N(z)=N^{-1/2}\sum_{i=1}^N\big(W(x_i+z)-\E W(X+z)\big),\\
 A_N=N^{-1/2}\sum_i y_i x_i,\qquad C_N=N^{-1/2}\sum_i y_i x_i^2 .
 \end{gathered}
\]
With $K_N=N^{-1/2}\sum_i y_i x_i^3$, the cubic identity gives
\begin{equation}\label{eq:fluct}
 Z_N(z):=\sqrt N(B_N(z)-B(z))
 =Y_N(z)+3A_N z^2+3C_N z+\frac{\sum_i y_i}{\sqrt N}z^3+K_N .
\end{equation}

The triple $(Y_N,A_N,C_N)$ converges weakly in $C^2([-1,1])\times\R^2$ to a centered Gaussian triple $(Y,A,C_0)$ with $Y$ independent of $(A,C_0)$. To verify this, take the joint finite-dimensional distributions of the first three processes $Y_N,Y_N',Y_N''$ together with the two coefficients. The ordinary multivariate CLT on the two independent sign groups gives the Gaussian limit. The means of the two signed coefficients tend to zero because $|\sum y_i|\le1$. Their cross covariances with the processes are $O(1/N)$ by the same fact. The limiting covariance of $(A,C_0)$ is that of $(X,X^2)$ and is nonsingular since any linear combination of $X$ and $X^2$ that is almost surely constant must have both coefficients zero, as the density is positive on an interval.

For tightness, the centered increments of each of the three summands before scaling are bounded by $C|z-z'|$ because $W$ has three bounded derivatives. Independence gives
\[
 \E|Y_N^{(j)}(z)-Y_N^{(j)}(z')|^4\le C|z-z'|^4,\qquad 0\le j\le2,
\]
by expanding the fourth power and retaining only single-index and paired terms. Values at zero have bounded second moments. The continuous-process tightness criterion \cite{Billingsley} gives tightness in $C([-1,1])^3$. The identities relating derivatives by integration are closed under uniform convergence. This proves the claimed $C^2$ convergence and independence, since evaluations on a countable dense set determine the paths.

Use the maximum of the three sup norms as the $C^2$ norm. The limiting event
\[
 \|Y\|_{C^2}<1/20,\qquad 1<A<2,\qquad |C_0|<1/20
\]
has positive probability. Indeed any centered Gaussian random element of a separable Banach space has positive mass in every ball about zero. To see this, cover the space by countably many balls of an arbitrarily small radius. Two independent copies have positive probability to lie in the same one, and their difference has the law of $\sqrt2$ times the original element. The coefficient event has positive probability by nonsingularity. The open-set bound for weak convergence gives a positive lower bound on the probabilities of the corresponding events for all large $N$.

On these events, \eqref{eq:fluct} gives $5\le Z_N''\le13$ on $[-1,1]$ for large $N$ and $|Z_N'(0)|\le1/5$. Thus the unique minimum on this interval occurs at $z_N$ with $|z_N|\le1/25$. Since $B$ vanishes there and is nonnegative, the same point uniquely minimizes $B_N$ on $[-1,1]$. Bounded loss and coercivity of $R$ restrict all empirical minima to a deterministic compact interval. On this interval $B_N\to B$ uniformly in probability by the variance bound at a finite net of points, the $O(1/N)$ label imbalance and the common Lipschitz bound. The population cost is bounded away from zero on the part outside $(-1,1)$. Intersecting with this localization event costs $o(1)$ in probability. On the intersection the unique global minimum satisfies
\[
 5/\sqrt N\le B_N''(z_N)\le13/\sqrt N .
\]
Use \eqref{eq:rank} and the positive upper and lower bounds for $R''$ on $[-1/4,1/4]$. The continuous and all grid problems reduce to the same function and gap. Their expected reciprocal upper bound thus follows from the continuous case of Theorem~\ref{th:main}, and the lower bound follows by integrating on this event.
\end{proof}

Here the mean empirical laws converge to the product of $f$ and the balanced label distribution. The population version of \eqref{eq:rank} gives zero gap for all interior displacements in the flat interval. The derivative of $m_z$ has score $R''(z)(a-z)$, which is nonzero and null by the rank-one formula. Thus Remark~\ref{rem:arc} again gives an interval in some $E_j$. By Theorem~\ref{th:pl} the best local PL coefficient is also of order $N^{-1/2}$ on the events in the proof.

\clearpage
\section*{Disclosure on AI use}
GPT-6.3 Astra was used to formulate the main results, develop and check the proofs, construct the sharpness examples, and search and review the literature. Codex also drafted and revised most of the manuscript. The author is responsible for all content.

\end{document}